\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=5.85in,height=8.15in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,enumitem}
\usepackage{xcolor}
\definecolor{sea}{RGB}{15,69,89}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={One finite graph distinguishes every field characteristic},
pdfauthor={David Ganz},pdfsubject={Fractional Haemers bounds and arithmetic of graph parameters}]{hyperref}
\setlist{leftmargin=1.65em}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}
\newcommand{\HH}{\mathcal H_f}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\FF}{\mathbb F}

\newcommand{\pr}{\mathcal P}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ch}{\operatorname{char}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\dg}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\alg}{\mathcal A}

\title{\bfseries One finite graph distinguishes every field characteristic}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
There is a finite graph whose fractional Haemers bounds over two fields
are equal exactly when their characteristics agree. We can require the
values in all odd prime characteristics to be algebraically independent
Liouville numbers. More generally a uniform enumeration of sets indexed
by odd primes gives one graph whose bound at each odd prime is rational
exactly when the corresponding set is finite. The value is uniformly
computable on those primes, yet its rationality set can be
$\Sigma^0_2$-complete. The graph can be connected of diameter two with
known independence numbers of all strong powers.

The proof stores a dyadic number in a finite system of polynomial
relations. Its rank loss at a reporting time detects the characteristic.
An expanding family of partial maps gives a discounted sum of these
losses. A linear error estimate lets one enforce the sum by a single
finite weight in a graph packing problem. We give the transformations
to ordinary graph bounds, including the elimination needed for
nonsymmetric idempotents.
\end{abstract}

\section{Introduction}\label{intro}

Let $G$ be a finite simple graph. Fix a field $k$. A block fitting
matrix for $G$ has one block row and one block column per vertex, with
$d\times d$ blocks over $k$. The diagonal blocks are identities and the
blocks for distinct nonadjacent vertices vanish in both orders. All
other entries are free. The fractional Haemers bound is
\[
 \HH(G;k)=\inf_{d\ge1}\ \inf_{M\ \text{fitting at size }d}
             \frac{\rk M}{d}.
\]
The block size is unbounded. The integer rank in the numerator is taken
in $k$, and its quotient by $d$ is taken in $\R$.

In the unblocked case the ranks belong to a fixed finite set. In
particular one graph cannot distinguish infinitely many characteristics
by the original Haemers bound. Here is what happens on allowing blocks.

\begin{main}\label{main:sep}
There is a finite connected graph $G$ of diameter two such that for
\emph{all} fields $k,k'$,
\[
 \HH(G;k)=\HH(G;k')\quad\Longleftrightarrow\quad
 \ch k=\ch k'.
\]
One may require that the bounds in odd prime characteristics form
an algebraically independent family of Liouville numbers. For some
positive integer $T$ one then has
\[
 \alpha(G^{\boxtimes j})=T^j\quad(j\ge1),\qquad
 \Theta(G)=\vartheta(G)=T .
\]
\end{main}

Here $\alpha$ is independence number, $\boxtimes$ denotes strong
product, $\Theta$ is Shannon capacity and $\vartheta$ is the Lov\'asz
number. A Liouville number is an irrational real admitting rational
approximations of error less than $q^{-n}$, with denominators $q>1$,
for every positive integer $n$. Algebraic independence refers to
polynomials over $\Q$ in finitely many distinct members of the family.

The same construction controls the dependence of the answer on a
program. Throughout, $\N$ includes zero. Write $\pr$ for the set of
odd primes. A uniformly computably enumerable family $(W_p)_{p\in\pr}$
means that a single program enumerates the pairs $(p,j)$ with
$j\in W_p\subseteq\N$. It may run forever between successive outputs.

\begin{main}\label{main:program}
From a program for such a family one can effectively construct
a finite graph $G$ and positive integers $N,T$ with the following
properties.
\begin{enumerate}
\item In characteristic zero the bound is $N$. The complex projective
rank of $\overline G$ is also $N$. In characteristic two the bound is
at least $N+1$.
\item In odd characteristic $p$ write $h_p=\HH(G;k)$. Then
$N-1\le h_p\le N$, and
\[
 \begin{aligned}
 h_p=N &\iff W_p=\varnothing,\\
 h_p\in\Q &\iff W_p\text{ is finite}.
 \end{aligned}
\]
Distinct primes with nonempty sets have distinct values. The values
for the infinite sets are algebraically independent Liouville numbers.
\item The reals $h_p$ are uniformly computable from the program and
$p$. They tend to $N$ as $p$ tends to infinity.
\item The graph has the connectivity, diameter and power identities
of Theorem~\ref{main:sep} with the supplied $T$.
\end{enumerate}
\end{main}

A computable real here comes with an algorithm giving a rational
approximation within $2^{-a}$ on input $a$. No oracle for deciding
finiteness of the enumerated sets is provided. This distinction is
essential to the next statement.

\begin{main}\label{main:complex}
For one fixed graph separating all characteristics the set
\[
 \{p\in\pr:\HH(G;\FF_p)\in\Q\}
\]
is $\Sigma^0_2$-complete under computable many-one reductions.
Algebraicity has the same test. Transcendence is
$\Pi^0_2$-complete. In another such example the order of the bounds on
the odd primes can be prescribed by any computable enumeration of the
odd primes without repetitions, with smaller values occurring earlier.
\end{main}

In the last assertion the enumeration has range all odd primes. The
order so obtained has type $\omega$. We will see why the first
report about a prime determines its position in that order.

\subsection{Context}

Shannon introduced zero-error capacity in \cite{Shannon}. Lov\'asz
\cite{Lovasz} evaluated the pentagon and supplied the semidefinite
bound used below. Haemers' linear algebra bound
\cite{Haemers} supplies different certificates, sensitive to the
coefficient field. The fractional version originated in work of
Blasiak \cite{Blasiak}. Bukh and Cox \cite{BC} developed its product
theory and separation properties. In particular their Theorem~19
gives, for a chosen positive characteristic, a graph separating that
characteristic from all others. Their separation factor can be made
arbitrarily large by varying the graph.

The quantifiers of Theorem~\ref{main:sep} put the graph before the
choice of either characteristic. The separation in our examples
shrinks along the primes. Indeed infinitely many numbers in the
interval $[1,|V(G)|]$ cannot have a uniform pairwise multiplicative
gap. In the language of Zuiddam's asymptotic spectrum
\cite{Zuiddam}, the coordinate given by evaluating at a single graph
is injective on the family of fractional Haemers points indexed by
characteristics. This assertion concerns that family only.

One can also ask whether fields of the same characteristic can be
separated by the fractional bound. Bukh and Cox discuss extensions of
finite fields in their concluding questions. The passage to blocks
allows scalar restriction with no ratio loss. Together with
specialization this proves the forward invariance for all fields in
Section~\ref{sec:base}. We include the short argument so that the
precise equivalence relation being separated is explicit.

The earlier work \cite{Ganz} treats universal inequalities for tables
of zero-error parameters. Approximating finite tables after rescaling
does not preserve the exact algebraic identities or infinitely many
distinct coordinates required here. Our proof instead realizes a
single series whose nonzero digits have disjoint supports across the
primes.

We will use projective rank in the sense of
\cite{CMR,MR,HPRS}. Orthogonal projections provide a convenient source
of examples over the reals. Upper estimates for achievable packing
ranks must also apply to arbitrary idempotents over fields of positive
characteristic. In this setting a subspace can be isotropic, and there
is no positivity argument for assembling many local constraints.
A separate row-space elimination in Section~\ref{sec:layer} is one
place where this difference matters.

\subsection{The two directions of the argument}

We outline the construction before giving the proof. Start with a
counter program which, at isolated times, reports a prime $p$. Write
$p$ in binary with $\ell$ digits. At the report make a scalar register
equal to $p/2^\ell$. This number lies in $[1/2,1)$ over the reals. In
every field of odd characteristic its denominator is invertible and
its numerator vanishes exactly at the reported characteristic. A
polynomial expression $M$ on the current configuration is the
identity away from reports and the register at a report.

A zero test on an unbounded counter is a separate issue. We encode
a counter $n$ by a power of a permutation. A finite list of
commutation, anticommutation and conjugation relations distinguishes
the zeroth power from all positive powers. The distinction is stable
under low-rank errors at cost polynomial in $n$. There are
finite signed permutation models with relative errors tending to zero.
The scalar register needs no such test by the control program. Its
only purpose is to change the rank of $M$.

One finite system now contains a root part and a tail part.
The root sees the initial configuration. There are $c$ copies of the
tail in a comparison to the configuration after one transition.
In dimension $D$, with relations violated by matrices of rank at most
$\eta$, the rank $r_t$ of the formal time-$t$ readout satisfies
\[
 r_t=(1-\epsilon_t)(1-c^{-1})D+c^{-1}r_{t+1}
            +O(B^t\eta).
\]
Here $\epsilon_t$ records the loss in the chosen field, and $B$ is
determined before $c$ is chosen. Thus $c>B$ gives a uniform estimate
\[
 \left|D-r_0-D(1-c^{-1})\sum_{t\ge0}\epsilon_t c^{-t}\right|
     \le K\eta .
\]
The factor $K$ is independent of both $D$ and the field. In the other
direction, truncated levels of the program with decreasing
multiplicities produce models with $\eta=o(D)$.

To convert this to a graph, we encode the equations by partitions of
idempotents and pairs required to annihilate each other. The
conjugation step uses Slofstra's constructions
\cite{SloEmbed,SloClosed}. A finite graph imposes the annihilation
conditions exactly. The sum of the shortfalls in the partition sizes
pays for the errors in the equations. Since the preceding bound is
linear, one fixed integer penalty suffices. The converse direction
requires turning approximate matrix relations into exact graph
conflicts. We can trim the individual idempotents after passing to
the graph, at vanishing relative cost. We do not assume that one can
repair the original presentation to an exact representation.

There are two remaining changes of objective. We replace integer
weights by independent copies and pass from optimizing a sum of
unequal ranks to optimizing one common rank. Complementing the graph
then gives the desired sign of the discounted sum. Finally, a
capacity construction leaves all the values shifted by the same
integer.

\tableofcontents

\section{Field reduction and the topology of characteristics}\label{sec:base}

This section records constraints on any attempt to separate the
characteristics. We work throughout with nonempty finite graphs, and
fields are commutative. We regard characteristic zero as one
additional point in the space of primes.

\subsection{Fields with the same characteristic}

For a block size $d$ and a nonnegative integer $r$, the existence of
a fitting matrix of rank at most $r$ is expressible by finitely many
polynomial equations over the prime field. Use entries of the free
blocks as variables. The polynomials are the $(r+1)$-minors. When $r$
is at least the matrix size this list is empty. The same integral
list, interpreted in the appropriate prime field, works at every
characteristic.

\begin{lem}[Scalar restriction]\label{lem:restriction}
Let $K$ be a field and $L/K$ a finite extension of degree $b$. A
fitting matrix over $L$ of block size $d$ and rank $r$ gives a fitting
matrix over $K$ of block size $bd$ and rank $br$.
\end{lem}
\begin{proof}
Choose a $K$-basis of $L$ and replace each entry by the matrix of
multiplication by that entry. This represents the original linear
transformation on the underlying $K$-space. Its image has dimension
$br$ over $K$. Zeros and identities are preserved. In particular,
each $I_d$ on a diagonal block becomes $I_{bd}$.
\end{proof}

\begin{prop}[Invariance]\label{prop:invariance}
If $k,k'$ have the same characteristic, then
$\HH(G;k)=\HH(G;k')$ for every $G$.
\end{prop}
\begin{proof}
Let $K$ be their common prime field. Equations solvable over $k$
generate a proper ideal over $K$, since evaluating at a solution
annihilates that ideal. Pass to a maximal ideal containing it.
By Zariski's lemma the residue field is a finite extension of $K$.
This is the residue-field form of the weak Nullstellensatz
\cite[Chapter 5]{AM}. Thus every attainable rank upper bound at a
given block size over $k$ holds over some finite extension of $K$.
By Lemma~\ref{lem:restriction}, the corresponding ratio is attainable
or improvable over $K$. Taking infima gives $\HH(G;K)\le\HH(G;k)$.
The reverse inequality follows by extending scalars, which preserves
rank by the minor characterization. Apply the same argument to $k'$.
\end{proof}

This reduction does not say that the minimum ranks at a fixed block
size agree. The degree of the finite extension can depend on the
matrix problem being solved. For example, representing a scalar in a
quadratic extension by multiplication doubles the block size. An
estimate requiring exact preservation of $d$ would need a different
argument.

\subsection{What can be seen at bounded block sizes?}

Let $b_d(G;p)$ denote the smallest rank at size $d$ over the algebraic
closure of the prime field of characteristic $p$, allowing $p=0$.
Write $h_G(p)$ for the unrestricted fractional bound, well defined by
Proposition~\ref{prop:invariance}. Then
\[
 h_G(p)=\inf_{d\ge1} b_d(G;p)/d .
\]

\begin{lem}[Finite exceptional sets]\label{lem:exception}
For fixed $G,d$ we have $b_d(G;p)=b_d(G;0)$ outside a finite set of
primes. In particular,
\[
 \limsup_{p\to\infty} h_G(p)\le h_G(0)
\]
for every $G$.
\end{lem}
\begin{proof}
Consider an individual finite polynomial system as above. If it is
inconsistent over $\overline{\Q}$, there is a certificate
$1=\sum_i g_i f_i$ over $\Q$. Indeed the ideal over $\Q$ cannot be
proper by the maximal ideal argument. Clearing denominators gives a
nonzero integer in the integral ideal. Reduction modulo a prime not
dividing this integer gives inconsistency.

In the other case choose a solution in a number field. Multiplication
by a suitable nonzero integer $a$ makes all its coordinates algebraic
integers. If these integral coordinates are $\beta_j$, the ring
$\Z[\beta_1,\ldots,\beta_s]$ is finite as a $\Z$-module, using monic
relations to reduce powers. It is torsion free and nonzero, so reduction
modulo $p$ gives a nonzero finite ring. Map to a residue field. When
$p\nmid a$, division by the image of $a$ recovers a solution over
a finite field of characteristic $p$. This proves the claim about
each rank test. There are only finitely many tests at size $d$.

Given $\epsilon>0$, choose $d$ with $b_d(G;0)/d<h_G(0)+\epsilon$.
For every sufficiently large prime this same quotient is an upper
bound on $h_G(p)$. Let $\epsilon$ tend to zero.
\end{proof}

The mechanism in Theorem~\ref{main:program} is compatible with this
finite-size restriction. If all odd characteristics give distinct
values, a bound on the allowed block size would prevent the
separation, even after passing to the algebraic closure. The proof
uses increasing dimensions to realize more and more of one and the
same infinite report sequence.

\begin{cor}\label{cor:top}
For the graphs of Theorem~\ref{main:program} with all $W_p$
nonempty, $p\mapsto h_G(p)$ is a homeomorphism of the one-point
compactification of the discrete primes onto its image, with the
point at infinity represented by zero characteristic.
\end{cor}
\begin{proof}
Continuity at zero follows from conclusion 3 of that theorem.
Elsewhere it is automatic. The map is injective by conclusions 1
and 2. Use compactness of the domain and the Hausdorff property of
$\R$.
\end{proof}

\subsection{Enumerating strict inequalities}

A subset of the primes is computably enumerable if a finite program
lists its elements, possibly with repetitions and without any
prescribed order. We write c.e.\ for this property.

\begin{prop}\label{prop:semidecide}
For every finite graph $G$ and rational $a$, the set
$\{p\in\pr:h_G(p)<a\}$ is c.e., uniformly in $G,a$. Conversely,
every c.e.\ subset of $\pr$ is such a set, with $a$ an integer and
$G$ satisfying the power identities of Theorem~\ref{main:sep}.
\end{prop}
\begin{proof}
Run the finite fitting tests over $\FF_p$ at all positive block sizes
in parallel for all odd primes. The strict inequality holds exactly
when one of those finite tests succeeds, by the definition of an
infimum and Proposition~\ref{prop:invariance}. In the reverse
direction take $W_p=\{0\}$ if $p$ appears in the enumeration and
$W_p=\varnothing$ otherwise. Theorem~\ref{main:program} gives the
claim with $a=N$.
\end{proof}

The proof of necessity uses no effectiveness assumption on the
infimum from below. In contrast, for the examples of the converse
we will have an effective two-sided error bound from truncation of
the series. Strict inequality with the limit point can still fail
to be decidable.

\section{Rank bounds, packings and equal-rank representations}\label{sec:rank}

\subsection{Two models on the same graph}

For a finite graph $H$ use either of the following models, with ambient
dimension $D\ge1$.
\begin{enumerate}
\item In the algebraic model assign to vertex $i$ an idempotent
$P_i$ on $k^D$. For each edge $ij$ require $P_iP_j=P_jP_i=0$.
\item In the orthogonal model use orthogonal projections on $\R^D$
or $\C^D$, with the same edge equations.
\end{enumerate}
We distinguish orthogonal projections over the reals from symmetric
idempotents over a general field. The latter terminology refers only
to transpose. No order on such a field is assumed.

Write $s(H)$ for the supremum of $\sum_i\rk P_i/D$ in the chosen
model. Zero ranks are allowed. Write $u(H)$ for the infimum of $D/r$
in the same model under the extra requirement $\rk P_i=r>0$ for every
$i$. The field and, where appropriate, the inner product convention
will always be specified by context. A nonnegative integer weight on
a vertex multiplies its contribution to the sum defining $s$.

In the complex orthogonal model $u(H)=\xi_f(H)$ is the projective
rank. Indeed mutually annihilating orthogonal projections are
precisely projections onto mutually orthogonal spaces, and their
ranks are dimensions. In the algebraic model the corresponding
statement uses a complement.

\begin{lem}\label{lem:fitting}
In the algebraic model over $k$,
\[
 u(H)=\HH(\overline H;k).
\]
\end{lem}
\begin{proof}
For a rank-$r$ idempotent $P_i$ choose an isomorphism $U_i$ from
$k^r$ to its image. Let $V_i$ be $P_i$ followed by the inverse of
that isomorphism. Then
\[
 P_i=U_i V_i,\qquad V_i U_i=I_r.
\]
Multiplying $P_iP_j=0$ by $V_i$ on the left and $U_j$ on the right
gives $V_i U_j=0$. Thus the block matrix $(V_i U_j)_{ij}$ fits
$\overline H$, with rank at most $D$ by its factorization.

Conversely let a fitting matrix of block size $r$ have rank $D$.
Factor it through $k^D$ by a rank factorization and partition the
two factors into the block rows $V_i$ and block columns $U_j$. The
diagonal gives $V_iU_i=I_r$. Then $U_iV_i$ are idempotents of rank
$r$ and the required products vanish. Taking infima proves equality.
\end{proof}

For a graph $G$ write $R(G)=u(\overline G)$, so the two parameters
of interest have the same graph argument. We record basic operations
for use in the capacity construction. In graph notation $\sqcup$
means disjoint union and $\vee$ means complete join, adding every
edge across the two vertex sets.

\begin{lem}\label{lem:operations}
In each model,
\[
 R(G\sqcup G')=R(G)+R(G'),\qquad
 R(G\vee G')=\max\{R(G),R(G')\}.
\]
\end{lem}
\begin{proof}
Repeat two equal-rank representations by direct sum to obtain a
common rank. For the first operation use disjoint ambient summands.
For the second place both representations in the larger of the two
ambient dimensions, extending by zero on complements. This proves
the upper bounds upon taking infima. Restriction to induced subgraphs
gives the lower bound for the second operation.

For the first operation let $A,B$ be the sums of the images in the
two groups of vertices in any representation. Every idempotent of
the first group kills $B$ and conversely. In the orthogonal model the
sums are orthogonal. In the algebraic model $A\cap B$ may be nonzero.
Pass to $(A+B)/(A\cap B)$. All the idempotents vanish on $A\cap B$,
so each induces an idempotent on this quotient. Its rank is unchanged:
a vector in its image lying in the intersection is both fixed and
killed. The two sums now give a direct sum decomposition. Each group
still acts with the original ranks on its own summand by idempotence.
This gives the sum lower bound.
\end{proof}

\begin{lem}\label{lem:penta}
For the cycle $C_5$ one has $R(C_5)=5/2$ in both models.
\end{lem}
\begin{proof}
The cycle is self-complementary. For $u(C_5)$ take five coordinate
directions indexed by the independent pairs, and at a vertex use the
two directions of the pairs containing it. This gives $5/2$.
For the converse let $U_0,\ldots,U_4$ be images in cycle order with
common rank $r$ in dimension $D$. Each $U_i$ is disjoint from the sum
of its neighbors, since the idempotent at $i$ fixes $U_i$ and kills
the sum. For even $i=0,2$ we have
\[
 \dim(U_i+U_{i+2})\le D-r
\]
by applying this at $i+1$. The directed distance
$d(U,V)=\dim(U+V)-\dim V$ satisfies the triangle inequality:
the map from $U$ to the quotient by $W$ has rank at most its rank
modulo $V$ plus the rank of $V$ modulo $W$. Hence
\[
 r=d(U_0,U_4)\le d(U_0,U_2)+d(U_2,U_4)\le 2(D-2r).
\]
This gives $2D\ge5r$.
\end{proof}

\subsection{Integer weights}

\begin{lem}\label{lem:weights}
Replace a vertex $v$ of weight $w_v\ge1$ by an independent set of
$w_v$ vertices, putting all cross edges over each edge. The
unweighted packing supremum of the resulting graph is exactly the
weighted packing supremum of the initial graph in each model.
\end{lem}
\begin{proof}
One can repeat the idempotent of $v$ at every copy. In the reverse
direction select a copy of largest rank for each $v$. The selected
idempotents give a valid assignment on the original graph, and
$w_v$ times the selected rank is at least the sum over its copies.
\end{proof}

\section{A transformation from packing to equal rank}\label{sec:layer}

Let $H$ have vertex set $[n]=\{1,\ldots,n\}$ with $n\ge1$. Fix
$L\ge n$. Form $\mathcal L_L(H)$ with $L$ vertices called anchors
and $nL$ further vertices $(i,l)$ with $i\in[n]$ and $l\in[L]$.
Call $l$ the layer. Use these edge rules.
\begin{itemize}
\item The anchors are a clique. Vertex $(i,l)$ is adjacent to all
anchors except the one numbered $l$.
\item Layer $l$ induces $H$.
\item Between distinct layers the vertices $(i,l)$ and $(j,h)$ are
adjacent precisely for $i\ne j$.
\end{itemize}

\begin{thm}[Layer formula]\label{thm:layer}
For every field in the algebraic model, and for both orthogonal
models,
\[
 u(\mathcal L_L(H))=L+n-s(H).
\]
\end{thm}

We give the two inequalities separately. The issue in the lower bound
is that, in a representation of equal rank, several vertices can
share space outside the anchors. We must recover much of their
assignment inside a \emph{single} anchor.

\subsection{Constructing the equal ranks}

Take idempotents of ranks $r_i$ packing $H$ in dimension $m$.
Use $L$ disjoint copies of the ambient space for the anchor
idempotents, and a private summand of dimension $m-r_i$ for each
$i$. In orthogonal models make all these summands orthogonal. At
$(i,l)$ use the old idempotent in copy $l$, the identity on the
private summand for $i$, and zero elsewhere. Every rank is $m$.
The only cross-layer sharing of private summands takes place at equal
first indices, where there is no edge. Within one layer the required
products vanish by the original assignment. The dimension is
\[
 Lm+\sum_i(m-r_i).
\]
Taking nearly optimal packings proves the upper bound.

\subsection{A geometric lower bound in the orthogonal case}

Suppose all ranks are $m$ in a space of dimension $Lm+f$. We have
$f\ge0$ since the anchors are a clique. Write $A_l$ for the anchor
spaces and $F$ for their common orthogonal complement. The image
at $(i,l)$ lies in $A_l\oplus F$. Project this image onto $F$ and
write $d_{i,l}$ for the dimension of the projection.

Whenever both first indices and layers differ, the projected spaces
are orthogonal. Indeed the original spaces are orthogonal by the
edge rule, and their anchor components already lie in orthogonal
spaces. Partition the $nL$ positions by the residue of $l-i$ modulo
$L$. Within a residue class first indices and layers are both
distinct since $L\ge n$. Consequently
\[
 \sum_{i,l}d_{i,l}\le Lf.
\]
Intersecting each assigned space with its own anchor retains
dimension $m-d_{i,l}$. These intersections are still orthogonal
on edges in their layer. By averaging, at least one layer gives a
packing in dimension $m$ of sum at least $nm-f$. Thus
$s(H)\ge n-f/m$, as needed.

\subsection{The algebraic elimination}

For arbitrary idempotents orthogonality of projected spaces is
unavailable. We first isolate a matrix assertion. The row and
column blocks of the matrix in the next lemma are both indexed by
pairs $(i,l)$. Individual block widths may differ.

\begin{lem}[Deleting row and column dimensions]\label{lem:delete}
Suppose $M$ is a matrix over a field, of rank at most $f$, with
\[
 M_{(i,l),(j,h)}=0\qquad(i\ne j,\ l\ne h).
\]
One can restrict the column inputs and the row tests separately
within each block so the resulting matrix is zero, at total
codimension at most $Lf$ across all input and test spaces.
\end{lem}
\begin{proof}
Regard rows as linear forms on the current direct sum of input
spaces. If the row space contains a nonzero subspace $T$ supported
only on inputs with first index $i$, let $T_h$ be its restrictions
to the single input space $(i,h)$. Cut that input space down to the
common annihilator of $T_h$, for each $h$. This loses at most
\[
 \sum_{h=1}^L\dim T_h\le L\dim T
\]
input dimensions and drops the matrix rank by at least $\dim T$.
The rank drops because the restriction map on the old row space
kills all of $T$. The row tests themselves have not been restricted.
The zero pattern persists throughout. Iterate while possible. The
strict rank decrease guarantees termination.

Write $r$ for the final rank. The total input loss is at most
$L(f-r)$. For each $i$ the map on the current row space deleting
the input blocks with first index $i$ is now injective. After this
deletion the row groups $(i,l)$ with $i$ fixed have pairwise
disjoint supports as $l$ varies: each can meet only the remaining
inputs of its own layer. Their row spaces therefore sum directly
after deletion. By injectivity, the sum of their ranks is at most
$r$ before deletion as well.

Within each original row block retain the linear combinations
annihilating the matrix on the surviving column inputs. The codimension
lost at this step is exactly the rank of that row group. Summing
over first indices costs at most $nr$. The resulting matrix is zero
and the total loss satisfies
\[
 L(f-r)+nr\le Lf .
\]
\end{proof}

\subsection{Recovering a packing}

Use an algebraic equal-rank representation in dimension $Lm+f$.
The anchors are mutually annihilating rank-$m$ idempotents. They
split the ambient space as a direct sum of their images $A_l$
and the image $F$ of identity minus their sum, with $\dim F=f$.
Both annihilation directions matter. At $a=(i,l)$ choose a
factorization $P_a=U_aV_a$ as in Lemma~\ref{lem:fitting}.
Then the image of $U_a$ is in $A_l\oplus F$, and $V_a$ kills
every $A_h$ with $h\ne l$. Denote their $F$ components by
$U_a^F,V_a^F$.

Apply Lemma~\ref{lem:delete} to the block matrix
\[
 M_{ab}=V_a^F U_b^F .
\]
It factors through $F$. If both indices differ, $V_a U_b=0$ by
the edge equation and the component through the anchors vanishes
because the layers differ. Thus $M$ has the required zero pattern.

At position $a$ let $X_a\subseteq k^m$ and
$Y_a\subseteq(k^m)^*$ be the surviving input and test spaces,
of codimensions $\alpha_a$ and $\beta_a$. The through-$F$ pairing
vanishes on $Y_a\times X_b$ for all $a,b$. At a single position
$V_aU_a=I_m$. The remaining pairing through $A_l$ is therefore
the ordinary dual pairing on $Y_a\times X_a$. Its rank $d_a$ is
at least $m-\alpha_a-\beta_a$, since the common annihilator
of $Y_a$ has dimension $\beta_a$.

Choose input vectors and tests realizing an identity subpair of
size $d_a$, by taking bases modulo the left and right kernels and
dualizing one of them. Use their images and tests through $A_l$ as
the factors of a rank-$d_a$ idempotent there. Along each edge of a
layer both the original products and their through-$F$ components
vanish on the selected subpairs. Hence the new products through
$A_l$ vanish. Summing the retained ranks over all layers gives at
least $nLm-Lf$. Some layer packs $H$ in its anchor with sum at
least $nm-f$. This proves the algebraic lower bound and completes
Theorem~\ref{thm:layer}.

\begin{remark}
Deleting inputs alone need not satisfy the loss estimate. For
example, a rank-one row supported on all $n+L-1$ allowed input
blocks of a row when $n>1$ can require a cut in every one of those blocks. The row
step after the single-index eliminations uses the specific
cross-layer zero pattern, rather than a dimension estimate for
arbitrary block restrictions.
\end{remark}

\section{A finite presentation criterion}\label{sec:criterion}

Our intermediate objects are finite lists of equations, independent
of the dimension of a solution. We describe precisely which features
of a list will be used. Throughout Sections~\ref{sec:criterion}--\ref{sec:read}
the fields used for the equations have $2$ invertible. Characteristic
two will enter by a separate obstruction in the graph construction.

\subsection{Rank errors and reversal}

Use the coefficient ring $\dg=\Z[1/2]$. Let $x_1,\ldots,x_s$ be
formal involutions. In evaluated tuples they satisfy $x_i^2=I$.
The formal reversal $*$ fixes the variables and the coefficients
and reverses the order of a word, extended additively. It satisfies
$(ab)^*=b^*a^*$. Thus a word in involutions has reverse equal to
its inverse. In arbitrary evaluations the reversed word need not
be its transpose. Reversal becomes transpose when the variables are
symmetric.

An equation $P=Q$ has residual rank $\rk(P-Q)$. A presentation
consists of finitely many such polynomial equations, together with
their reversals. We use the unnormalized rank distance
\[
 d(A,B)=\rk(A-B)
\]
for matrices of equal shape. This distance ignores sizes of nonzero
entries and satisfies
\begin{align}
 d(A+B,C+D)&\le d(A,C)+d(B,D),\nonumber\\
 d(AB,CD)&\le d(A,C)+d(B,D) .\label{eq:lip}
\end{align}
The product estimate follows by adding and subtracting $CB$.
Multiplying an error on either side by any compatible matrix cannot
increase its rank. Invertible multipliers preserve rank. We write
$A\simeq_e B$ for $d(A,B)\le e$. All constants in rank estimates
are real numbers or integers outside the coefficient field.

\begin{lem}[Expression estimate]\label{lem:expression}
Let $f$ be a fixed tuple of noncommutative polynomial expressions
on a tuple of matrices, and let $b$ bound the number of variable
leaves in each expression tree. For the maximum of the coordinate
rank distances,
\[
 d(f(X),f(Y))\le b\,d(X,Y).
\]
An error in any fixed list of input relations propagates through
a finite sequence of additions and multiplications with an
effective constant independent of the field and dimension.
\end{lem}
\begin{proof}
Induct from the leaves using \eqref{eq:lip}. For substitutions
at several sites, give each leaf its own bound, zero at unchanged
constants, and add the bounds at internal nodes. Exact cancellations
can be performed before or after the estimate.
\end{proof}

This type of rank error also appears in linear sofic approximations
\cite{AP}. We use only finite matrix estimates and a quotient of
sequences, and spell out the elementary facts needed about that
quotient.

\subsection{Events and specifications}

For a sign variable $x$ the two events are
$(I+x)/2$ and $(I-x)/2$. These idempotents are complementary in
every evaluation. Conversely any idempotent $E$ gives a sign $2E-I$.
The readout is always one specified event.

\begin{defn}\label{def:spec}
A presentation with readout $E$ controls a family of fractions
$\lambda_k\in[0,1]$ if the following hold.
\begin{enumerate}
\item There is an effective integer $K_0$ such that on every
evaluation in dimension $D$ with all residual ranks at most $\eta$,
\[
 |\rk E-D\lambda_k|\le K_0\eta.
\]
\item Over each field there are evaluations in dimensions tending
to infinity with symmetric sign variables and $\eta=o(D)$. Over
the reals the symmetry is for the ordinary Euclidean form.
\end{enumerate}
The readout fraction in these evaluations automatically tends to
$\lambda_k$ by the first requirement.
\end{defn}

Here and below effective constants may be replaced by larger integers.
A separate effective procedure for the approximating evaluations in
the second requirement will not be needed for graph construction.
One must distinguish this existence assertion from the quantitative
upper bound, which applies to all evaluations, including nonsymmetric
ones.

\begin{thm}[From relations to one graph]\label{thm:compiler}
Given a presentation satisfying Definition~\ref{def:spec} and its
bound $K_0$, one can effectively construct a finite graph $G_0$
and an integer $N_0$ with
\begin{align*}
 \HH(G_0;k)&=N_0-\lambda_k &&(\ch k\ne2),\\
 \HH(G_0;k)&\ge N_0+1 &&(\ch k=2),\\
 \xi_f(\overline{G_0})&=N_0-\lambda_{\R}.
\end{align*}
Here the last assertion assumes $\lambda_{\R}=\lambda_{\C}$.
The same equality holds for real projective rank.
\end{thm}

We prove this theorem in Sections~\ref{sec:partitions}--\ref{sec:opt}.
The proof is independent of what the fractions represent. Its
central requirement is linearity of the bound in Definition~\ref{def:spec}.
A bound of order $\sqrt{\eta D}$, for instance, would leave a
possible gain at arbitrarily small positive normalized violation
against any fixed finite penalty.

\subsection{The quotient used for the existence direction}

For a fixed field and a sequence of dimensions $D_j\to\infty$,
let
\[
 \alg=\prod_j M_{D_j}(k)\Big/\mathcal I,\qquad
 \mathcal I=\{(A_j)_j:\rk A_j=o(D_j)\}.
\]
Subadditivity and the product estimate show that $\mathcal I$ is a
two-sided ideal and is preserved by transpose. Thus polynomial
relations exact in $\alg$ mean relations with residual ranks $o(D_j)$
on representatives. No claim of convergence of all normalized ranks
is involved. If two sequences represent the same element, their
normalized ranks differ by a quantity tending to zero by the reverse
triangle inequality for rank.

For a fixed integer $m\ge1$, the analogous quotient for dimensions
$mD_j$ identifies with $M_m(\alg)$. A block matrix has rank at least
that of any one block and at most the sum of all block ranks, proving
both directions of the assertion. This justifies using block formulas
in the quotient. The fixed size of the amplification matters.

For the converse inequalities, a quotient by $o(D)$ alone would
forget the rate of convergence. We will use explicit identities in
a free algebra there, giving bounds at the original scale of the
partition deficiencies.

\section{Encoding polynomial equations by partitions}\label{sec:partitions}

\subsection{The allowed constraints}

Use a finite set of names for events. Each name $p$ denotes an
idempotent. A partition is a nonempty list of distinct names required
to sum to the identity and annihilate one another in both orders.
A conflict between two distinct names means that the corresponding
products vanish in both orders. Names can recur in different
partitions. We require that every name occurs in some partition,
adding a fresh complementary name if needed.

In this and the next two sections all algebraic deductions are valid
in any unital associative algebra over $\dg$. This feature will make
the error bound field independent. We initially allow relations
$iji=k$ between involutions, called conjugacies, which are eliminated
in Section~\ref{sec:conj}. All occurrences of $i,j,k$ in a conjugacy
denote sign variables with their own binary partitions.

\begin{lem}[Commuting signs]\label{lem:commuting}
A requirement that finitely many signs commute pairwise, with a
specified subset of joint sign assignments allowed, can be written
using only partitions and conflicts. Any given union of assignments
can itself be read as an event.
\end{lem}
\begin{proof}
For each sign use its binary partition. Add a partition with one part
per allowed assignment. Place a conflict between each of its parts
and every inconsistent part of a binary partition. Multiplying the
assignment sum by a fixed binary part on the left and on the right
identifies the latter with the sum of the matching parts. Indeed
an assignment part is fixed on both sides by the correct binary
part, by the complementary decomposition. It follows that all
signs commute and the joint assignment parts are the corresponding
products of binary parts.

Conversely take these products for commuting signs with the given
restrictions. They sum to identity by expansion and vanish for the
forbidden assignments. The same binary-part mechanism reads a union:
add a binary partition and conflict each assignment with its wrong
side. A requirement that all assignments vanish can be imposed by a
conflict between two different singleton partitions.
\end{proof}

In particular, we may require signed product identities in commuting
families. A constant positive sign has its negative event forced
to zero by conflict with a fresh singleton partition. Fresh binary
partitions can name a sign equal or opposite to another by conflicting
the inconsistent pairs. Explicit duplicates allow us to avoid loops
and repeated names inside any partition.

\subsection{Writing a polynomial as a word sum}

Clear powers of two from each equation. Move all terms to one side,
expand products, and view an integer coefficient as repetitions with
the appropriate sign. Double the sum, then add cancelling pairs
$I,-I$ until the number of summands is a power of two $m=2^a$ with
$a\ge1$. Use the same $m$ for every equation by further padding.
Doubling is reversible over $\dg$. Pad words on the right by the
identity to have the same positive length within each equation.
The result has the form
\[
 \sum_{s\in\{0,1\}^a} w_s=0,\qquad
 w_s=y_{s,1}\cdots y_{s,h},
\]
where each letter is a sign variable, its negative, or a constant sign.
One may place the entire sign of a word on its first letter.
The reversed equation is the vanishing of $\sum_s w_s^{-1}$.
It is here that closure under reversal enters the existence proof.

Introduce signs $Z_j,F_j$ for $1\le j\le a$. Require commutation
between distinct pairs, and with all original variables. Within a
pair use the conjugacy
\[
 F_j Z_j F_j=-Z_j .
\]
The target on the right can be a new sign naming the opposite.
Use Lemma~\ref{lem:commuting} for the joint $Z$ partition $E_s$,
taking eigenvalue $(-1)^{s_j}$ in position $j$. Also use it for the
joint $F$ partition and let $Q$ be the part for all positive signs.
Then
\[
 F^t=\prod_j F_j^{t_j},\qquad
 Q=\frac1m\sum_t F^t,\qquad F^t E_s F^t=E_{s+t}
\]
with binary addition in the subscript.

\begin{lem}[Compressions]\label{lem:compress}
For every $s$,
\[
 QE_sQ=Q/m,\qquad E_s Q E_s=E_s/m.
\]
\end{lem}
\begin{proof}
The first expression is independent of $s$, since $QF^t=F^tQ=Q$
and the translates of $E_s$ exhaust the partition. Sum over $s$.
For the other expression use the average defining $Q$. For $t\ne0$
one has $E_sF^tE_s=F^t E_{s+t} E_s=0$ by distinctness of the parts.
\end{proof}

\subsection{Implementing the controls}

For each position $l$ use a sign $C_l$ commuting with the $Z$'s by
a joint assignment partition. In sector $s$ require $C_l$ to agree
with $y_{s,l}$ by conflicts between the sector-and-sign parts of $C_l$
and the inconsistent binary events for that letter. For a negative
letter exchange the two binary events. The following argument
requires no commutation between two different original letters.

Write $P_\pm=(I\pm C_l)/2$ and $D_\pm=(I\pm y_{s,l})/2$.
Then $E_sP_\pm$ is a joint assignment part and
$E_sP_\pm D_\mp=0$. Since $E_s$ commutes with the letter,
\[
 E_sD_+=E_s(P_++P_-)D_+=E_sP_+ .
\]
The same holds for the negative projection. Consequently
\[
 C_l=\sum_s E_s y_{s,l},\qquad
 W=C_1\cdots C_h=\sum_s E_s w_s.
\]
All these deductions take place in the algebra with exact relations.

Starting with $2Q-I$ as a sign, conjugate successively by
$C_h,\ldots,C_1$ to obtain $2WQW^{-1}-I$. Use fresh signs for the
successive targets. Impose a conflict between its positive event
and $Q$. Using both orders and multiplying by $W$ or its inverse
gives exactly
\[
 QWQ=QW^{-1}Q=0.
\]
As the words commute with $Q$ and $E_s$, Lemma~\ref{lem:compress}
gives
\[
 0=QWQ=\frac1m\left(\sum_s w_s\right)Q .
\]
Sandwich by $E_t$ and use the second compression identity to get
$(\sum_s w_s)E_t=0$. Summing over $t$ establishes the intended
equation. The inverse compression establishes its reversal.

\subsection{Extension of solutions}

Given a tuple solving the signed-word equations and their reversals,
amplify it by $m$ identical copies indexed by binary strings. On the
copy index put the diagonal signs $Z_j$ and the flips $F_j$. For
$C_l$ use the block diagonal operator with block $y_{s,l}$ on
index $s$. It is an involution, including when some letters have a
negative sign. The displayed compression identities, now applied
in the forward direction, show that both conflicts hold. Assignment
partitions are products of commuting sign projections. The conjugated
signs are involutions by construction.

If the starting signs are symmetric under transpose, all the new
signs and event parts are symmetric. For the conjugates this follows
because a symmetric involution is its own transpose inverse. These
facts also hold in the sequence quotient of
Section~\ref{sec:criterion}. The original output event is repeated
on the diagonal $m$ times, so the readout fraction is unchanged.

\section{Elimination of conjugacies and exclusion of characteristic two}
\label{sec:conj}

The next two doublings are the linear-plus-conjugacy construction
of Slofstra \cite[\S4]{SloClosed}. We provide the block identities
because the argument must work over general coefficient fields, with
a fixed amplification and a specified readout. For the group-theoretic
background see also \cite{SloEmbed,SV}.

\subsection{First doubling}

Retain every partition and conflict already imposed, and temporarily
remove the conjugacies from the system. For each old sign $x$ use
new signs $y_x,z_x,w_x$ and use one additional common sign $f$.
Impose the commuting products and commutations
\[
 x=y_xz_x=fw_x,\qquad y_x z_{x'}=z_{x'}y_x\quad\text{for all }x,x',
\]
where in particular $f$ commutes with each $w_x$. Use the temporary
conjugacies $f y_x f=z_x$. Replace each original $aba=c$ by
\[
 w_a y_b w_a=z_c.
\]
All remaining conjugacies have commuting middle sign and target.
Indeed this is part of the cross-family commutation above. From
the replacement equation, conjugation by $f$ gives
$w_a z_b w_a=y_c$. Multiply to get $w_a b w_a=c$. Conjugation
by $f$ yields $aba=c$, since $f$ commutes with $c=fw_c$.

For the converse put
\[
 D(u,v)=\begin{pmatrix}u&0\\0&v\end{pmatrix},\qquad
 J(u,v)=\begin{pmatrix}0&u\\v&0\end{pmatrix}.
\]
Duplicate the original tuple diagonally, writing $x$ also for its
old unamplified value inside block formulas. Set
\[
 y_x=D(x,I),\quad z_x=D(I,x),\quad
 w_x=J(x,x),\quad f=J(I,I).
\]
Then $w_a y_b w_a=D(I,aba)$, exactly $z_c$. The remaining relations
hold by block multiplication. This uses no tensor independence
between the various $x$. Symmetries under transpose are preserved.

\subsection{Second doubling}

For each remaining conjugacy $iji=k$ with $jk=kj$, introduce seven
fresh signs $u_1,\ldots,u_7$. Replace the conjugacy by six triples
of commuting involutions with product $I$:
\begin{equation}\label{eq:triples}
\begin{array}{lll}
 (i,u_1,u_2),&(j,u_2,u_3),&(u_3,u_4,u_5),\\
 (i,u_5,u_6),&(k,u_6,u_7),&(u_1,u_4,u_7).
\end{array}
\end{equation}
These are assignment constraints of Lemma~\ref{lem:commuting}.
Their correctness in the reverse direction follows from
\[
 iji=(u_1u_2)(u_2u_3)(u_5u_6)
     =u_1u_3u_5u_6=u_1u_4u_6=u_7u_6=k .
\]
Every cancellation here is adjacent, or uses commutation within a
specified triple.

Conversely double the space once, duplicating every existing sign
diagonally. In the order $u_1,\ldots,u_7$ take
\begin{equation}\label{eq:double}
\begin{gathered}
 J(i,i),\quad J(I,I),\quad J(j,j),\quad J(ji,ij),\\
 D(jij,i),\quad D(jk,I),\quad D(j,k).
\end{gathered}
\end{equation}
Every matrix squares to identity, using $jk=kj$ for $u_6$. The first
two triples follow at once. For the third and fourth,
\begin{align*}
 J(j,j)J(ji,ij)&=D(jij,i),\\
 D(i,i)D(jij,i)&=D(ijij,I)=D(jk,I).
\end{align*}
The fifth uses $kjk=j$. For the last one,
$J(i,i)J(ji,ij)=D(j,iji)=D(j,k)$. In a triple of involutions where
the first two multiply to the third, they commute since the product
equals its inverse, giving pairwise commutation. This verifies all
of \eqref{eq:triples}.

The factors in \eqref{eq:double} are symmetric when $i,j,k$ are,
because $(ji)^\top=ij$ in that case. New signs for different
conjugacies use the same doubling independently. The construction
has now removed all conjugacies. Together with the word-sum
construction the amplification so far is $4m$.

\subsection{A parity square}

The partitions and conflicts so obtained make sense in characteristic
two, where the sign formulas do not. Add a separate parity square
to obtain a uniform positive cost in that characteristic. We use the
commuting-line parity pattern of \cite{Peres,Mermin}.

Use nine binary partitions in a three by three array. For each
row and column take its assignment partition with an even number of
negative answers, except for the last column where the number is odd.
Conflict with inconsistent outcomes as in Lemma~\ref{lem:commuting}.
These are instructions solely about event names. They use no scalars
other than zero and one in the event relations.

In characteristic two, for a line $L$ let $P_i^-$ denote the negative
events. The matching-assignment proof gives
\[
 \sum_{i\in L}P_i^-=\pi_L I,\qquad
 \pi_L=\begin{cases}
 1&\text{for the last column},\\
 0&\text{otherwise}.
 \end{cases}
\]
Indeed each allowed assignment contributes the parity of its
negative answers times its event. Adding the six equations counts
every negative event twice, yielding $0=I$. This is an identity in
the universal algebra with these relations over $\FF_2$.

For fields with two invertible take an additional tensor factor of
dimension four. Use
\[
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
and put $A=Z\otimes I$, $B=I\otimes Z$, $C=I\otimes X$,
$D=X\otimes I$. Use the array
\[
 \begin{pmatrix}
 A&B&AB\\
 C&D&CD\\
 AC&BD&ACBD
 \end{pmatrix}.
\]
The pairs $A,D$ and $B,C$ anticommute, with all other pairs of
the four signs commuting. Hence $AC$ and $BD$ commute, and $AB$
and $CD$ commute. The negative parity in the final column follows
from $ACBD=-ABCD$. All signs are symmetric and the assignment
projections can be formed exactly. The total fixed amplification
including this last tensor factor is $16m$.

\begin{prop}\label{prop:partitions}
From the original finite presentation one obtains a list of
partitions and conflicts with a named readout event $e$ as follows.
\begin{enumerate}
\item Over $\dg$ the exact event relations imply the polynomial
relations, evaluating each original sign by $2p_+-I$ with $p_+$
its positive event. The original readout evaluates to $e$.
\item Any exact solution in a unital $\dg$-algebra extends after
fixed amplification, repeating the readout diagonally. The extension
preserves transpose symmetry in matrix algebras and in the sequence
quotients when the input signs are symmetric.
\item In characteristic two the event relations imply $I=0$.
\end{enumerate}
\end{prop}
\begin{proof}
Combine Section~\ref{sec:partitions} and the three steps above. If
necessary exchange the labels of the original output sign so its
positive part is the specified readout. Equivalently introduce a
new sign naming the negative by complementary binary conflicts.
The original readout then equals the designated positive event
exactly in the universal algebra.
\end{proof}

\section{The finite penalty and exact graph conflicts}\label{sec:opt}

\subsection{A quantitative consequence of exact identities}

Let $H_0$ have one vertex for each event name, and all edges of
partition cliques and conflict pairs. The construction avoided loops
by using fresh names. Index the $b$ partitions by $B$ with
multiplicity, even if two lists specify the same clique. In a
packing in dimension $D$ let $r_p=\rk P_p$ and put
\[
 \delta=\sum_B\left(D-\sum_{p\in B} r_p\right).
\]
Every summand is nonnegative and equals
$\rk(I-\sum_{p\in B}P_p)$ by mutual annihilation. Thus $\delta$
bounds every residual rank of a partition sum; all idempotence
and edge-product relations hold exactly.

\begin{lem}[Ideal estimate]\label{lem:ideal}
For any fixed list of noncommutative polynomial consequences of
the event relations, where consequence means identity in the
quotient of the free algebra over $\dg$ by the defining two-sided
ideal, the residual ranks in a packing are bounded by $C\delta$
for an effective $C$ in every field with two invertible. The
analogous statement over $\FF_2$ holds for fields of
characteristic two.
\end{lem}
\begin{proof}
Let $R_j$ be the relators consisting of idempotence, both products
on edges and the partition sums minus identity. For a polynomial
consequence $P=0$ we have a finite expression
\[
 P=\sum_{a=1}^{h} L_a R_{j(a)} M_a
\]
in the free algebra. In a packing every summand has rank at most
$\delta$ by the product rule. Take the maximum number of terms
over the list. Such expressions can be found by enumerating finite
lists of polynomials with coefficients in the indicated computable
ring and testing equality by collecting the coefficients of words.
Termination for each required polynomial follows from the exact
identities. This search does not require a decision algorithm for
ideal membership.
\end{proof}

Applying this lemma to Proposition~\ref{prop:partitions} gives a
bound $C_0\delta$ on all original equation errors. In a packing
use $2P_+-I$ for each sign and take a positive readout as in that
proposition. These are exact involutions even if two complementary
events in the graph have sum of rank less than $D$. A negative
readout that has been renamed can equivalently be read with an
additional rank error bounded by the ideal estimate. Consequently
there is an effective $C_1$ such that
\[
 r_e\le D\lambda_k+C_1\delta .
\]
We absorb the constant of Definition~\ref{def:spec} into $C_1$.
The characteristic-two identity gives another effective constant
$C_2$ with
\[
 D\le C_2\delta\qquad(\ch k=2).
\]
The second inequality applies to arbitrary algebraic packings in
those fields. No sign interpretations in characteristic two have
been made.

\subsection{Lift and trim}

Conversely suppose we have the approximate symmetric models of the
definition over some field with two invertible. Use the quotient of
sequences from Section~\ref{sec:criterion} and apply the fixed
amplification of Proposition~\ref{prop:partitions}. Denote the new
dimensions by $M$, suppressing the sequence index. There are
representatives $B_p$ of the events such that
\[
 \rk(B_p^2-B_p)=o(M),\quad \rk(B_pB_q)=o(M)\quad(pq\in E(H_0)).
\]
The partition sums miss identity by rank $o(M)$, and the normalized
readout tends to $\lambda_k$. All statements hold simultaneously
because the system is finite. In the real model first replace each
$B_p$ by $(B_p+B_p^\top)/2$, which changes rank distance by $o(M)$
by symmetry in the quotient.

\begin{lem}[Trimming]\label{lem:trim}
There are actual packings $P_p$ in these dimensions with
$\rk(P_p-B_p)=o(M)$ for all $p$. In the real model they may be
taken orthogonal.
\end{lem}
\begin{proof}
The subspace $\ker(B_p^2-B_p)$ is invariant under $B_p$ because
the polynomial commutes with $B_p$. Its codimension is $o(M)$.
On this subspace keep $B_p$ and on a complement put zero, choosing
the orthogonal complement in the real case. The new maps $J_p$ are
idempotents, orthogonal projections in the real case, and
$\rk(J_pJ_q)=o(M)$ on every oriented edge by \eqref{eq:lip}.

Inside the image of $J_p$ retain
\[
 U_p=\im J_p\ \cap\!\!\bigcap_{q:\,pq\in E(H_0)}\!\ker J_q .
\]
The codimension in $\im J_p$ is bounded by
$\sum_{q:\,pq\in E(H_0)}\rk(J_q J_p)=o(M)$. Project $\im J_p$
onto $U_p$ and compose this projection after $J_p$, using the
orthogonal projection in the real case. The result $P_p$ fixes
$U_p$, has image $U_p$, and kills the kernel of $J_p$. Since $U_q$
lies in that kernel whenever $p,q$ conflict, we have $P_pP_q=0$
in both directions. The final changes have rank $o(M)$ by the
codimension estimate.
\end{proof}

This argument treats rank errors on edges separately from the
partition deficits. Partitions can remain inexact in the packings.
In fact the total deficit is $o(M)$ by the finite perturbation
bounds. The graph does not impose exact sums except through the
optimization objective. This is why no general stability theorem
for representation equations is needed here.

\subsection{Finishing the graph transformation}

Choose an integer $K\ge\max\{1,C_1,2C_2\}$. Give each vertex weight
\[
 w_p=K\,\#\{B:p\in B\}+\one_{\{p=e\}}.
\]
Every weight is positive. The normalized weighted objective is
\[
 Kb+\frac{r_e-K\delta}{D}.
\]
In fields with two invertible its supremum is $Kb+\lambda_k$
by the upper bound and Lemma~\ref{lem:trim}. In characteristic two
it is at most $Kb-1$, since $r_e\le D$ and $K\delta\ge2D$. For
complex orthogonal packings the upper estimate holds by the
algebraic one over $\C$, and the lower estimate follows by extending
the real orthogonal packings. The hypothesis
$\lambda_{\R}=\lambda_{\C}$ therefore gives the same answer there.

Apply Lemma~\ref{lem:weights} to obtain an unweighted graph $H$
of order $n=\sum_p w_p$. Set
\[
 G_0=\overline{\mathcal L_n(H)},\qquad N_0=2n-Kb.
\]
Theorem~\ref{thm:layer} and Lemma~\ref{lem:fitting} give exactly the
claims of Theorem~\ref{thm:compiler}. In particular $N_0$ is positive,
since $n\ge Kb+1$ by the nonempty partitions. The entire graph
transformation uses the finite relations, the distinguished event
and effective rank-error bounds. It uses neither the values of the
limits nor the dimensions at which a prescribed accuracy is achieved.

\section{A zero test using conjugate involutions}\label{sec:test}

We turn to constructing the required presentation. The purpose of
this section is to encode an unbounded counter by a single operator
coordinate. A scalar residue field would identify different counter
values in characteristic $p$. We use powers of an invertible operator
instead. Only the distinction between zero and positive is needed by
the control program.

\subsection{The finite relations}

Let $A,B$ be involutions. Let $L,R,V$ each be the product of two
fresh involutions. Their inverses are the reversed products. Define
\[
 A_n=L^n A L^{-n},\qquad
 [X,Y]=XY-YX,\qquad \Ad_U X=UXU^{-1}.
\]
The commutator here is additive. Use the relations
\begin{align}
 AB&=-BA,& [A_1,B]&=0,\label{eq:origin}\\
 [R,L^2]&=0,&[R,B]&=0,&\Ad_R A_1&=A_3,\label{eq:odd}\\
 \Ad_V L&=L^2,&[V,A]&=[V,B]=0 .\label{eq:doublel}
\end{align}
Add all reversals. With a formal pair of coordinates $C,C^-$
write
\[
 Z(C,C^-)=\tfrac12\big(I-(CAC^-)B(CAC^-)B\big).
\]
This polynomial will be used only as a test at an intended pair of
powers, or inside a polynomial computation whose error from such
powers is separately estimated.

\begin{prop}\label{prop:test}
Suppose all residual ranks in
\eqref{eq:origin}--\eqref{eq:doublel} are at most $\eta$ and the
underlying signs are involutions. Then for $n\ge0$,
\[
 d\big(Z(L^n,L^{-n}),\one_{\{n=0\}} I\big)
     \le 20(n+1)^3\eta.
\]
\end{prop}
\begin{proof}
At zero use $AB\simeq_\eta -BA$ to get $ABAB\simeq_\eta-I$.
For positive $n$ put $a_n=\rk[A_n,B]$. Then $a_1\le\eta$.
If $n=2j+1$, conjugating
$A_n=L^{2j}A_1L^{-2j}$ by $R$ changes the corresponding expression
for $A_{n+2}$ in rank distance by at most $(2j+1)\eta$: commuting
through the $j$ copies of $L^2$ on each side costs $2j\eta$, and
the middle comparison costs $\eta$. For the inverse copies use
$d(X^{-1},Y^{-1})=d(X,Y)$ for invertible matrices. Also
$\Ad_R B\simeq_\eta B$. Comparing additive commutators gives
\[
 a_{n+2}\le a_n+2(n+1)\eta\qquad(n\text{ odd}).
\]
For doubling, substitute $\Ad_V L\simeq_\eta L^2$ in both powers
and use the relations for $A$ and $B$. Thus
\[
 a_{2n}\le a_n+2(2n+2)\eta\qquad(n\ge1).
\]
Starting from $1$ one reaches any positive $n$ first by increments
of two to its odd part, then by doubling. There are at most $n$
steps and the intermediate indices do not exceed $n$. This bounds
$a_n$ by $(1+4n(n+1))\eta$. Finally,
\[
 d(A_nBA_nB,I)=d(A_nBA_nB,BA_nA_nB)=a_n .
\]
Division by two is permitted. The stated slightly looser bound covers
both cases.
\end{proof}

The appearance of $R$ in the presentation is important. The
doubling equation alone propagates the commutation only to powers
of two from $1$. The odd step supplies all remaining starting
indices at polynomial cost. An estimate that grew exponentially in
$n$ would still allow a sufficiently large discount base in some
applications, but the polynomial estimate avoids having to compare
such growth with the growth of expression trees.

\subsection{Why approximate models are appropriate}

If a finite permutation $L$ were used in an exact solution in
nonzero dimension, some positive power of $L$ would be identity.
Proposition~\ref{prop:test} with $\eta=0$ would then give incompatible
answers at that exponent and at zero. Accordingly the models below
satisfy the finite relations with \emph{vanishing relative} rank
error. Each fixed range of counter values is handled to arbitrary
precision in sufficiently large dimension. A later discount estimate
will control the entire infinite sequence uniformly for the reverse
inequality.

It would be insufficient to postulate a representation on an infinite
set with the desired conjugacies. For the graph packing lower bound
we need actual sequences of finite matrices. We build them using
finite sets with small boundary in a group of permutations, in the
spirit of the F\o lner criterion \cite{Folner}. The details also
give the required symmetry under transpose.

\section{Finite signed permutation models}\label{sec:models}

\subsection{Permutations of dyadic rationals}

Let $\Omega=\Z[1/2]$ as a countable set. On $\Omega$ put
\[
 L(x)=x+1,\qquad V(x)=2x,\qquad
 R(x)=\begin{cases}
 x+2&x\text{ an odd integer},\\
 x&\text{otherwise}.
 \end{cases}
\]
They are permutations. In particular the exceptional set for $R$
is stable under translation by two, and $R$ and $L^2$ commute.
Also $VLV^{-1}=L^2$, $R(1)=3$ and $V(0)=R(0)=0$.
Let $\Lambda$ be the group they generate under composition.

\begin{lem}\label{lem:folner}
There are finite nonempty $F_j\subseteq\Lambda$ with
\[
 |gF_j\mathbin{\triangle}F_j|/|F_j|\longrightarrow0
 \quad\text{for every fixed }g\in\Lambda.
\]
\end{lem}
\begin{proof}
First consider the subgroup generated by all $V^i LV^{-i}$ and
$V^i RV^{-i}$ with $i\in\Z$. For any finite subcollection choose
nonnegative integers $a,b$ sufficiently large so the global translations
are by elements of $D=2^{-a}\Z$ and all exceptional sets for the
piecewise translations are unions of classes modulo $2^b\Z$ inside
$D$. Indeed the exceptional set for index $i$ is
$2^i+2^{i+1}\Z$, with translation by $2^{i+1}$. Both this translation
and the translation $2^i$ lie in $D$ for large enough $a$.

Each chosen permutation preserves $D$, permutes the finite set of
its classes modulo $2^b\Z$, and acts on each class by translation.
On $\Omega\setminus D$ it acts by a single translation. These
properties are closed under composition and inversion. In the group
generated by the finite subcollection, the kernel of the action
on classes is therefore abelian: its members translate each class
separately and translate the complement. In fact the kernel embeds
into a finite product of copies of $2^{-a}\Z$ by recording these
translations. It is free abelian of finite rank and of finite index.

Here is the small-boundary construction for this subgroup. Write
each member as $r k$ with $r$ in a finite set of coset representatives
and $k$ in the abelian kernel. For each of the finitely many left
translations $s$ under consideration write $sr=r'k_{s,r}$. Large
integer boxes in a basis of the kernel have small relative symmetric
difference under translation by all the $k_{s,r}$ simultaneously.
This follows by bounding the lost points in strips of fixed width
along the faces of the box. In rank zero use the singleton box.
Taking the union of the translates of a common box by all $r$ gives
the claim for the finite subcollection.

For an integer $h\ge1$ apply this construction to
\[
 V^{-j} L^{\pm1} V^j,\quad V^{-j} R^{\pm1} V^j
             \qquad(-h\le j\le h)
\]
with relative errors at most $1/h$. Denote the resulting finite
set by $E$. Form
\[
 F_h=\bigcup_{j=-h}^h V^j E.
\]
The levels are disjoint. Every finite product of piecewise translations
of the indicated type has bounded displacement on $\Omega$ in its
ordinary real metric, whereas a nontrivial power of $V$ has unbounded
displacement. Equality of a point in one level with a point in another
would identify such a power with such a product.

Left translation by $L^{\pm1}$ or $R^{\pm1}$ loses at most the
indicated relative error on each level. Under either direction of
$V$ only the two end levels contribute to the symmetric difference,
in relative proportion $2/(2h+1)$. A telescoping union bound along
a word proves the assertion for every fixed group element.
\end{proof}

\subsection{From small boundary to a matrix model}

For $F=F_h$, each left action by a generator gives a partial bijection
on $F$, defined where both endpoints are in $F$. Extend it to a
permutation arbitrarily by matching the unused domain and range.
The inverse permutation agrees with the partial action of the inverse.
For a fixed word in generators and inverses, all successive partial
actions agree with the true actions outside $o(|F|)$ starting points,
as $h\to\infty$. To see this, require each intermediate group element
to lie in $F$; the bad set is contained in a finite union of
translates of the boundary sets of Lemma~\ref{lem:folner}.

Introduce the finite set of sites
\[
 S=\{g^{-1}(0):g\in F\}.
\]
Use a vector space with basis indexed by pairs $(g,\omega)$ with
$g\in F$ and $\omega\in\{0,1\}^{S}$. The permutation matrices
representing the three generators act on the first coordinate,
leaving $\omega$ unchanged. We denote the matrices by $L,R,V$
as well. At the sector indexed by $g$, define $A$ to flip the bit
at $g^{-1}(0)$ and $B$ to multiply by
$(-1)^{\omega(g^{-1}(0))}$. Both are symmetric involutions
on the full space. In each sector they anticommute exactly.

For a fixed group word $U$, the conjugate $UAU^{-1}$ on sector $g$
flips the bit at
\[
 (U^{-1}g)^{-1}(0)=g^{-1}(U(0))
\]
whenever the required partial action follows the genuine orbit. The
same rule describes the site of a conjugated sign $B$. Such a site
belongs to $S$ because $U^{-1}g\in F$ there. For $U=L$ the site
is different from $g^{-1}(0)$, so the flip commutes with $B$.
For $U=RL$ it is the same as for $U=L^3$. Both $R$ and $V$ preserve
the origin. These facts give all the conjugations involving $A$ and
$B$ outside a vanishing fraction of sectors. The equations involving
only $L,R,V$ there follow from the actual permutation identities.

\begin{prop}\label{prop:finite}
There are symmetric-involution models for
\eqref{eq:origin}--\eqref{eq:doublel} and their reversals with all
residual ranks $o(D)$ as the dimension $D$ grows. The same signed
matrices work over $\R$ and over all fields with two invertible.
\end{prop}
\begin{proof}
Each sector has the same size $2^{|S|}$. If two matrices agree on
the basis columns of all but $o(|F|)$ sectors their difference has
rank at most $o(|F|)2^{|S|}=o(D)$ in every field. There are only
finitely many words to check for the defining equations. Finally
factor any permutation into two involutions. On a cycle indexed by
$\Z/m\Z$ the maps $j\mapsto-j$ followed by $j\mapsto1-j$ compose
to the forward rotation. Combining the reflections on all disjoint
cycles gives involutive permutations of the whole space. Their
matrices are symmetric. Reversal of the defining words therefore
gives transposes with the same rank errors.
\end{proof}

\section{The control program and the scalar test}\label{sec:program}

\subsection{What counts as a step}

A program has finitely many states and finitely many nonnegative
integer counters, initially zero. Each state performs one of:
\begin{enumerate}
\item increment a specified counter and go to a fixed state,
\item test a specified counter for zero, taking one successor on
zero and decrementing and taking the other successor otherwise,
\item change state without changing a counter.
\end{enumerate}
The third operation includes an idle loop. The program runs for
infinitely many steps. Time $t$ refers to the configuration before
the step at $t$. Each counter value at time $t$ is at most $t$.

Such programs can simulate the enumerations of the introduction.
We recall enough of the counter-machine construction
\cite{Minsky} to make explicit which operations are assumed.
Represent a finite stack of symbols by a nonnegative integer, taking
the top symbol to be the least significant digit. Use nonzero
digits in a fixed base larger than the alphabet. The empty stack
has code zero. Pushing a digit multiplies by the base and adds the
digit. Transfer units from the original counter to an auxiliary
counter, adding the fixed base number of units for each unit
removed. Pop by transferring in groups of the base, with the
remainder in the finite control. This divides by the base and reads
the last digit. Testing for empty uses the second instruction,
restoring a decremented unit if needed.

Two stacks and a current symbol in finite control simulate a tape:
moving left pushes the current symbol onto the right stack and
pops from the left, returning a blank if empty. The rightward rule
is symmetric. A finite list of tapes can be used in this way, and
the scratch counters can be emptied between transfers. An enumerator
can maintain a finite list of pairs already reported and suppress
duplicates by scanning this list. All these steps have effective
finite descriptions. The time taken by one tape operation may be
very large, so the weighting used below counts only the actual
elementary counter steps.

\subsection{The extra register}

In addition to the finite control and counters there is a dyadic
register $s$, initially zero, updated in a step by one of
\[
 s\longmapsto s,\quad 0,\quad s/2,\quad(s+1)/2 .
\]
The choice depends only on the current control state. The program
never tests $s$. Reporting is indicated by specified control states.
At every reporting time the value of $s$ in the ordinary real
interpretation will be in $[1/2,1]$. At all times it is in $[0,1]$.

For each pair $(p,j)$ to be reported, reset the register and supply
the binary digits of $p$ from least to most significant, one digit
at a time by the last two instructions. Any other steps while working
out the digits leave the register unchanged. After $\ell$ digits
$b_0,\ldots,b_{\ell-1}$ the register is
\[
 2^{-\ell}\sum_{i=0}^{\ell-1}2^i b_i=p/2^\ell .
\]
Enter a reporting state for one step and leave it. Use the usual
binary expansion with leading bit one in the most significant place.
The same formula is meaningful in every field with two invertible
and is zero there exactly in characteristic $p$.

For example, for $p=13$ the incoming digits are $1,0,1,1$. The
values after the four digit updates are
\[
 \frac12,\quad\frac14,\quad\frac58,\quad\frac{13}{16}.
\]
In characteristic five the third value vanishes, yet the final
value is nonzero. By testing only at the designated reporting state
the construction assigns the loss to thirteen alone. This also
explains why a polynomial involving the control events is needed
in the readout.

\subsection{Implementing the scalar coordinate}

The presentation uses involutions as generators. An arbitrary scalar
update in the program will be carried by a polynomial of such
generators. We need control of both the attainable scalars and the
transpose condition. A uniform dimension for the auxiliary factor
is convenient.

\begin{lem}\label{lem:scalar}
The polynomial $\sigma(X,Y)=(XY+YX)/2$ in two involutions admits
the following realizations with symmetric signs of size $16$.
\begin{enumerate}
\item For every $s\in\Q\cap[-1,1]$ there is a rational realization
$\sigma(X,Y)=sI$.
\item For every $s\in\FF_p$, $p$ odd, there is a realization over
$\FF_p$ with $\sigma(X,Y)=sI$.
\end{enumerate}
\end{lem}
\begin{proof}
Take
\[
 X=\begin{pmatrix}I&0\\0&-I\end{pmatrix},\qquad
 Y=\begin{pmatrix}sI&H\\H&-sI\end{pmatrix},
 \qquad H^\top=H,\qquad H^2=(1-s^2)I .
\]
Then $Y^2=I$ and the off-diagonal terms cancel in the indicated
polynomial. In the rational case $1-s^2$ is a nonnegative rational
and is a sum of four rational squares by Lagrange's theorem
\cite{HW}, applied after clearing a square denominator.
For $1-s^2=\sum_{i=1}^4 a_i^2$ set
\[
 H_1=(a_1),\qquad
 H_{i+1}=
 \begin{pmatrix}a_{i+1}I&H_i\\H_i&-a_{i+1}I\end{pmatrix}.
\]
Induction gives $H_4$ of size eight with the required square.
In the odd prime field every scalar $d$ is a sum of two squares:
the two sets of squares and of $d$ minus squares have
$(p+1)/2$ elements each and hence intersect. Use the same recursion
with the last two $a_i$ zero.
\end{proof}

The rational case extends by scalars to arbitrary characteristic-zero
fields. No common reduction modulo all primes of the rational factor
matrices is required. Only the defining polynomial $\sigma$ has
fixed coefficients; the realizing involutions may depend on the
field.

\subsection{Rank loss at the readout}

Let $o$ denote an expression for the reporting indicator, which
will take the values zero and identity on intended configurations.
Write $s$ for the scalar coordinate and form
\[
 M=I-o+os .
\]
Introduce a fresh readout precursor $E$ given by the positive event
of a sign, and an auxiliary expression $B_*=\sigma(X_*,Y_*)$ with
two new sign variables. Impose
\begin{equation}\label{eq:read}
 EM=M,\qquad 2MB_*=E
\end{equation}
and the two reversals. The designated readout for the graph is
$I-E$.

\begin{lem}\label{lem:read}
For any matrices satisfying \eqref{eq:read} with residual ranks at
most $\eta$ one has
\[
 |\rk M-\rk E|\le\eta .
\]
At a scalar configuration with $M=mI$ and $m$ in the prime field
the equations and their reversals can be realized with symmetric
signs on a factor of dimension $16$, when in characteristic zero
$m$ is either zero or in $[1/2,1]$.
\end{lem}
\begin{proof}
The first equation gives $\rk M\le\rk E+\eta$ and the second
$\rk E\le\rk M+\eta$. For $m=0$ take $E=B_*=0$. Otherwise take
$E=I$ and $B_*=(2m)^{-1}I$, using Lemma~\ref{lem:scalar}. In
characteristic zero the factor of two ensures the inverse scalar
lies in the allowed interval. Both scalar expressions may use
the same factor with independent choices of the pairs of signs.
All reversals hold by transposition.
\end{proof}

The freedom to evaluate $B_*$ independently in every configuration
is useful. Its inverse-like behavior is only needed at time zero
of the rank comparison on the entire model. It is absent from
the transition polynomial. Thus repeated substitution never requires
inverting a perturbed matrix, nor is there a request to compute a
discontinuous function of an arbitrary matrix by polynomials.

\section{Encoding one update and controlling iterates}\label{sec:update}

We fix any one program with the instructions of
Section~\ref{sec:program}. This section specifies the full tuple on
which the transition polynomial acts. Distinguish a coordinate,
which is the value of a fixed polynomial of sign generators, from
the individual signs used to present it. Only the former need to be
transported under the update.

\subsection{The tuple and its intended configurations}

Use a tuple $\mathbf X$ with the following entries.
\begin{itemize}
\item The fixed operators $A,B,L,L^{-1},R,R^{-1},V,V^{-1}$ of
Section~\ref{sec:test}. The inverse coordinates are reversed words.
\item A pair $C_j,C_j^-$ for each counter. The first is a product
of two fresh involutions and the second the reversed word.
\item For each control state $q$ a positive event $D_q$ of a fresh
sign.
\item A single scalar coordinate $s=\sigma(X_s,Y_s)$ of two
further signs as in Lemma~\ref{lem:scalar}.
\end{itemize}
Use the fixed relations
\eqref{eq:origin}--\eqref{eq:doublel} on the first group. We can
require a partition of the $D_q$ by imposing pairwise zero products
in both orders and sum identity. No relations between a counter
and the fixed operators need be imposed at every point.

Define $\mathbf X^0$ to retain the first group, to put both members
of every counter pair equal to $I$, to put the starting state event
equal to $I$ and the others zero, and to put the scalar equal to zero.
It is a polynomial tuple in the original coordinates. For a given
field, let $\mathbf X^{[t]}$ be the intended tuple at time $t$
formed with the same fixed operators. Its counter pair for value $n$
is $L^n,L^{-n}$, its control events are zero and identity according
to the actual program, and its scalar is the dyadic register value
interpreted in the field times $I$. Thus
$\mathbf X^{[0]}=\mathbf X^0$.

\subsection{The transition}

Enumerate all directed branches $e$ out of control states, distinguishing
the two outcomes of a test even if the target states coincide.
For a branch out of $q$ let its weight $W_e$ be
\[
 \begin{cases}
 D_q &\text{for an unconditional step},\\
 D_q Z(C_j,C_j^-)&\text{for the zero outcome at }j,\\
 D_q (I-Z(C_j,C_j^-))&\text{for the positive outcome at }j.
 \end{cases}
\]
These are ordered products. Let $\Delta_{e,j}\in\{-1,0,1\}$ be the
change of counter $j$ on branch $e$. The polynomial transition $f$
copies the fixed coordinates, sends the coordinate for state $q'$
to $\sum_{e:\operatorname{target}(e)=q'} W_e$, and has counter
updates
\[
 \sum_e W_e L^{\Delta_{e,j}} C_j,\qquad
 \sum_e W_e C_j^- L^{-\Delta_{e,j}} .
\]
Here $L^{-1}$ in either formula is a tuple coordinate. For a scalar
instruction $g_q$ leaving state $q$ the new scalar is
$\sum_q D_q g_q(s)$. Finally put
\[
 o(\mathbf X)=\sum_{q\ \text{reporting}}D_q,\qquad
 M(\mathbf X)=I-o(\mathbf X)+o(\mathbf X)s .
\]
The same symbol $M$ will denote this polynomial and its evaluation,
as appropriate.

On an intended tuple, if the zero tests were exact, just one weight
would be identity and the rest zero, giving exactly the next
configuration. For arbitrary tuples the new pairs need not be
mutual inverses. All iterates $f^t$ are taken by formal polynomial
substitution of every coordinate, including the members with
superscript minus. No inverse operation occurs in the iterates.

\begin{example}
Suppose state $q$ tests counter $j$, leaves the register unchanged,
and takes states $q_0,q_1$ according to the zero and positive
outcomes. The contributions of the two branches to the first member
of the pair for $j$ sum to
\[
 D_q Z(C_j,C_j^-) C_j
 +D_q(I-Z(C_j,C_j^-))L^{-1} C_j .
\]
For an intended zero register $C_j=I$ this becomes $D_q$ up to the
error of the test. For a positive value $n$ it becomes $D_q L^{n-1}$
to the same type of precision. The discrepancy in the scalar update
at an intended configuration is zero since its instruction is
selected by $D_q$ alone.
\end{example}

\subsection{Finite error estimates}

Let $a_t$ be one if time $t$ is a report whose register is zero
in the chosen field and zero otherwise. Thus
$M(\mathbf X^{[t]})=(1-a_t)I$. The distinction between this scalar
and its rank will introduce the field dependence without a choice of
transition polynomials depending on the field.

\begin{lem}\label{lem:iterate}
There are effective integers $B_0\ge 2$ and $C_0\ge1$ depending only
on the program such that the following hold for every $t\ge0$.
\begin{enumerate}
\item The expression tree for $p_t=M\circ f^t$ has at most
$C_0 B_0^t$ nodes, counting constants as leaves.
\item If the fixed relations have residual ranks at most $\eta$,
then
\[
 d(p_t(\mathbf X^0),(1-a_t)I)\le C_0 B_0^t\eta.
\]
\end{enumerate}
\end{lem}
\begin{proof}
Choose $B_0$ larger than the maximum expression size of one
coordinate update and at least two. Count binary additions and
multiplications, with signed dyadic constants as needed. Substituting
one copy of the tuple update for each variable leaf multiplies size
by at most $B_0$. This proves the first assertion and by
Lemma~\ref{lem:expression} bounds the rank Lipschitz constant of $f$
by $B_0$.

On $\mathbf X^{[t]}$ every counter is at most $t$. By
Proposition~\ref{prop:test}, every branch weight differs from its
intended value by rank at most $20(t+1)^3\eta$. Multiplication by
the indicated powers and registers cannot increase that error.
Adding the finitely many contributions gives
\[
 d(f(\mathbf X^{[t]}),\mathbf X^{[t+1]})
 \le A_0(t+1)^3\eta
\]
with $A_0$ at most twenty times the number of branches, increasing
it if necessary. Write $e_t=d(f^t(\mathbf X^0),\mathbf X^{[t]})$.
By the triangle inequality
\[
 e_{t+1}\le B_0 e_t+A_0(t+1)^3\eta,\qquad e_0=0.
\]
Divide by $B_0^{t+1}$ and sum. The numerical series
$\sum_{j\ge0}(j+1)^3/2^{j+1}=26$ bounds the resulting coefficient
of $A_0\eta$. The value follows by differentiating the geometric
series three times using the operator $z\,d/dz$. Compose with the
fixed output expression and enlarge $C_0$ to cover the size bound.
\end{proof}

The fact that $B_0$ depends only on the transition and the readout,
before we add the amplification relations, will be crucial. If the
operator used to make many copies were substituted at every leaf
of these expressions, the ratio of successive error bounds might
be as large as the copying factor.

\section{A rank recurrence with a geometric tail}\label{sec:tail}

\subsection{The remaining relations}

Choose an integer $c>B_0$ with $c\ge3$. Introduce complementary
root and tail events $P,T$ as the two sign events of one variable,
so $T=I-P$ exactly. Require
\begin{equation}\label{eq:initial}
 [P,Y]=0,\qquad PY=P Y^0
\end{equation}
for every tuple coordinate $Y$ with corresponding initial expression
$Y^0$. Require events $Q_1,\ldots,Q_c$ to partition identity by
all ordered zero products on distinct indices and the sum relation.
Use new signs $x_j,y_j$ and words $U_j=x_j y_j T$ for $1\le j\le c$.
Require
\begin{equation}\label{eq:tail}
 U_j=Q_j U_j T,\qquad U_j^*U_j=T,\qquad U_j U_j^*=Q_j .
\end{equation}
Here $U_j^*=T y_j x_j$, with no transpose assumption.
Use the polynomial operation on matrices
\[
 \Phi(A)=\sum_{j=1}^c U_j A U_j^*.
\]
Impose the coordinate relations
\begin{equation}\label{eq:trans}
 \Phi(Y)=f_Y(\mathbf X)
\end{equation}
for all tuple coordinates. Also impose \eqref{eq:read} for
$M=M(\mathbf X)$ and add all reversals. This completes the
presentation. Every coefficient belongs to $\dg$.

We now work in a tuple of signs in dimension $D$, with all residual
ranks at most $\eta$. Constants in $O(\eta)$ in the rest of this
section are effective, allowed to depend on the finite presentation
including $c$, and independent of the field, $D$, and the time index.
In particular they need not be small as a function of $c$.

\subsection{The copying map}

\begin{lem}\label{lem:copy}
For every matrix $A$ in the ambient dimension,
\begin{align*}
 \rk T &= D/c+O(\eta),\\
 \rk P &= (1-c^{-1})D+O(\eta),\\
 \rk\Phi(A)&=c\rk(TAT)+O(\eta).
\end{align*}
\end{lem}
\begin{proof}
Write $\mathcal U$ for the block row $(U_1,\ldots,U_c)$ and
$\mathcal V$ for the block column with entries $U_j^*$. Put
$\mathcal T=\diag(T,\ldots,T)$. By \eqref{eq:tail},
\[
 \mathcal U\mathcal V\simeq_{(c+1)\eta} I_D,\qquad
 d(\mathcal V\mathcal U,\mathcal T)\le(3c(c-1)+c)\eta .
\]
Indeed on an off-diagonal block insert the support $Q_j,Q_k$
on the inside of $U_j^*U_k$ at cost at most $2\eta$ and use
$Q_j Q_k\simeq_\eta0$. Sum the block errors. The diagonal blocks
use the initial-event equations. The words ensure
$\mathcal U\mathcal T=\mathcal U$ and
$\mathcal T\mathcal V=\mathcal V$ exactly.

The first two assertions follow since
\begin{align*}
 D-(c+1)\eta&\le\rk(\mathcal U\mathcal V)
 \le\rk\mathcal T=c\rk T,\\
 c\rk T&\le\rk(\mathcal V\mathcal U)+O(\eta)\le D+O(\eta).
\end{align*}
For the third assertion let $\mathcal A=\diag(A,\ldots,A)$.
Then
\[
 \Phi(A)=\mathcal U\mathcal T\mathcal A\mathcal T\mathcal V,\qquad
 \mathcal V\Phi(A)\mathcal U
   =(\mathcal V\mathcal U)\mathcal A(\mathcal V\mathcal U).
\]
The first formula gives the upper bound by rank through the middle
factor. The right side of the second formula differs from
$\mathcal T\mathcal A\mathcal T$ by rank at most twice the preceding
block error estimate. Multiplication cannot increase rank, giving
the lower bound.
\end{proof}

\subsection{Transporting polynomials}

The operation $\Phi$ need not preserve multiplication on all
matrices, even when the copying equations hold exactly. A tail
compression intervenes at each product. It is therefore necessary
to control the tuple on which the polynomial is evaluated.

\begin{lem}\label{lem:transport}
For a polynomial expression $q$ with $l$ nodes one has
\begin{align}
 d(\Phi(q(\mathbf X)),q(f(\mathbf X)))&=O(l\eta),\label{eq:transport}\\
 d(P q(\mathbf X) P,P q(\mathbf X^0)P)&=O(l\eta),\label{eq:root}\\
 \rk q(\mathbf X)&=\rk(P q(\mathbf X)P)+\rk(T q(\mathbf X)T)
                              +O(l\eta).\label{eq:split}
\end{align}
The constants do not depend on the choice of expression.
\end{lem}
\begin{proof}
For a generator coordinate $Y$ replace its value by
$\widetilde Y=PYP+TYT$. The two off-diagonal blocks have rank
at most $\eta$ each by the commutation requirement in
\eqref{eq:initial}. Thus
$d(q(\mathbf X),q(\widetilde{\mathbf X}))\le2l\eta$.
Every subtree at the modified tuple now commutes with $T$ exactly.
These are replacements of coordinate matrices for purposes of a
rank estimate, with no need for them to be evaluations of the
original sign words.

For matrices $A,B$ commuting with $T$ we have
\[
 \begin{aligned}
 \Phi(A)\Phi(B)
 &=\mathcal U\mathcal A(\mathcal V\mathcal U)
                  \mathcal B\mathcal V\\
 &\simeq_{(3c(c-1)+c)\eta}
       \mathcal U\mathcal A\mathcal T\mathcal B\mathcal V
 =\Phi(AB).
 \end{aligned}
\]
In the last equality move $\mathcal T$ past $\mathcal A$ and
absorb it into $\mathcal U$. The estimate costs only a constant
times $\eta$ at a multiplication node, independent of the sizes
of the two child expressions. Addition is exact. At a constant leaf,
$\Phi(I)=\mathcal U\mathcal V$ differs from $I$ by rank at most
$(c+1)\eta$, and the same estimate holds after multiplying by a
scalar. At a variable leaf use \eqref{eq:trans} and
$d(\Phi(Y),\Phi(\widetilde Y))\le2c\eta$.
Induct through the tree using \eqref{eq:lip}, and pay another
$2cl\eta$ to restore $q(\mathbf X)$ on the left. This gives
\eqref{eq:transport} without an additional factor for tree depth.

For \eqref{eq:root} make the same block replacement in the initial
tuple, which consists of fixed coordinates and constants. The two
root tuples differ by at most $\eta$ per coordinate by
\eqref{eq:initial}. The root block of an expression evaluated on
a block diagonal tuple is just that expression on the root
coordinates, with constant identity the identity of the root
space. Apply Lemma~\ref{lem:expression} there and restore each
tuple with the previous error estimate.

Finally on the block diagonal tuple the two ranks in
\eqref{eq:split} add exactly. Restore the tuple at most three
times, once in each rank, paying at most $6l\eta$ in total.
\end{proof}

\section{The readout bound and its attainment}\label{sec:read}

\subsection{Summing the rank inequality}

Set
\[
 \lambda_k=(1-c^{-1})\sum_{t\ge0}a_t c^{-t},
\]
where $a_t$ is the indicator defined before
Lemma~\ref{lem:iterate}. This is an ordinary real series over the
nonnegative integers, irrespective of the field of the matrices.

\begin{prop}\label{prop:bound}
There is an effective $K_0$ independent of the field with two
invertible such that in every evaluation of the presentation with
residual ranks at most $\eta$,
\[
 \big|\rk(I-E)-\lambda_k D\big|\le K_0\eta .
\]
\end{prop}
\begin{proof}
Write $r_t=\rk p_t(\mathbf X)$ where $p_t=M\circ f^t$.
Lemma~\ref{lem:iterate} and \eqref{eq:root} give
\[
 \rk(P p_t(\mathbf X) P)
     =(1-a_t)(1-c^{-1})D+O(B_0^t\eta).
\]
In fact the initial expression is within rank $O(B_0^t\eta)$ of the
scalar $(1-a_t)I$, and $\rk P$ has the estimate in
Lemma~\ref{lem:copy}. For the tail, the identity
$p_t(f(\mathbf X))=p_{t+1}(\mathbf X)$ is a polynomial substitution.
Thus \eqref{eq:transport} and Lemma~\ref{lem:copy} give
\[
 c\rk(T p_t(\mathbf X) T)=r_{t+1}+O(B_0^t\eta).
\]
Adding by \eqref{eq:split} yields an effective constant $A_1$ such
that
\[
 \left|r_t-(1-a_t)(1-c^{-1})D-c^{-1}r_{t+1}\right|
 \le A_1 B_0^t\eta .
\]
Multiply by $c^{-t}$ and sum through time $h$. The intermediate
rank terms cancel. We obtain
\begin{align*}
 &\left|r_0-c^{-h-1}r_{h+1}
 -(1-c^{-1})D\sum_{t=0}^h (1-a_t)c^{-t}\right|\\
 &\hspace{4em}\le A_1\eta\sum_{t=0}^h (B_0/c)^t
 \le \frac{A_1}{1-B_0/c}\eta .
\end{align*}
Since $r_{h+1}\le D$, the remaining term vanishes as $h$ grows,
with the evaluation and its dimension fixed. The sum over all
times on the left gives $D(1-\lambda_k)$. Now
$r_0=\rk M(\mathbf X)$ differs from $\rk E$ by at most $\eta$
by Lemma~\ref{lem:read}. The idempotent $E$ has complementary
rank $D-\rk E$. This proves the assertion with any integer at
least $1+A_1/(1-B_0/c)$.
\end{proof}

The estimate is valid even when some individual time errors exceed
$D$. It uses the rank inequality at every time and summability of
its stated upper bounds. In particular, it is not necessary to know
how long the program waits for its next report, or whether any such
report will occur.

\subsection{Constructing models from finite time intervals}

For a fixed time cutoff $h$ take the signed permutation models of
Proposition~\ref{prop:finite}. Denote their internal dimension,
after tensoring with the factor of size sixteen for scalars, by $d$.
At time $t$ use $c^{h-t}$ copies of this space. The full dimension is
\[
 D_h=d\sum_{t=0}^h c^{h-t}=d\frac{c^{h+1}-1}{c-1}.
\]
For the moment keep $h$ fixed while allowing the accuracy of the
signed permutation model to improve. The internal matrices are
identical at each copy for the fixed coordinates.

Put the intended tuple $\mathbf X^{[t]}$ on each time-$t$ copy.
Each required counter power of $L$ is itself a permutation and can
be factored into two involutive permutations as in
Proposition~\ref{prop:finite}, with the inverse given by reversal.
Use constant signs for the state events. At time $t$ choose the scalar
factors from Lemmas~\ref{lem:scalar} and \ref{lem:read}. The readout
$I-E$ is the scalar $a_t I$ there. The scalar generators may vary
from one level to the next; equation \eqref{eq:trans} uses just the
scalar coordinate, and neither of its two defining signs separately.
All these choices give symmetric involutions on the full direct sum.

Take $P$ to be the time-zero projection and $T$ the projection onto
times $1,\ldots,h$. The tuple commutes with $P$, with exact
initialization. For each $t<h$ partition the time-$t$ copies into
groups of $c$ indexed by the time-$(t+1)$ copies. For each $j$
map a time-$(t+1)$ copy to the $j$-th member of its group by
identifying corresponding basis vectors. This gives a partial
permutation $U_j$ from the whole tail to a coordinate subspace of
the levels $0,\ldots,h-1$. Let $Q_j$ select that subspace. Extend
the partial permutation arbitrarily to a permutation of all basis
vectors and factor it into two involutions as above. Restricting
on the right by $T$ gives the required word for $U_j$. Its reversal
is its transpose.

The equations \eqref{eq:tail} and pairwise zero products of the
$Q_j$ are exact. Their sum misses just time $h$. On level $t<h$
the tuple transported by $\Phi$ is precisely the intended time
$t+1$ tuple, whereas the prescribed polynomial tuple there is
$f(\mathbf X^{[t]})$. The discrepancy has rank at most
\[
 A_0(t+1)^3\eta_{\rm int}
\]
per copy, with $\eta_{\rm int}$ the maximum internal residual rank
in the fixed relations. This follows from the single-step estimate
inside the proof of Lemma~\ref{lem:iterate}. On the last level we
allow the entire dimension $d$ as error. Symmetry makes every
reversed equation the transpose of its original and hence of
equal residual rank.

For each $h$ choose a sufficiently accurate signed permutation
model so that
\[
 (1+A_0)(h+1)^3 \eta_{\rm int}/d\le 1/(h+1).
\]
This is possible by Proposition~\ref{prop:finite}. Now let $h$
increase. All residual ranks divided by $D_h$ tend to zero, since
the additional contribution $d/D_h$ of the last level tends to zero.
Moreover
\[
 \frac{\rk(I-E)}{D_h}
  =\frac{\sum_{t=0}^h c^{h-t}a_t}{\sum_{t=0}^h c^{h-t}}
   \longrightarrow (1-c^{-1})\sum_{t\ge0}c^{-t}a_t.
\]
Thus the approximations attain the value of the rank inequality.

\begin{thm}[Discounted report theorem]\label{thm:discount}
Fix any counter program with a dyadic register as in
Section~\ref{sec:program}, such that at each report the real register
value is in $[1/2,1]$. For all sufficiently large integers $c$, with
an effective threshold, there are a finite graph $G_0$ and an
integer $N_0$, constructed from the program and $c$, such that
\[
 \HH(G_0;k)=N_0-(1-c^{-1})
           \sum_{\substack{t\ge0\ \mathrm{report}\\ s_t=0\ \mathrm{in}\ k}}
                   c^{-t}
 \qquad (\ch k\ne2).
\]
Also $\xi_f(\overline{G_0})=N_0$ and in characteristic two the
fractional Haemers bound is at least $N_0+1$.
\end{thm}
\begin{proof}
The previous construction and Proposition~\ref{prop:bound} verify
Definition~\ref{def:spec}. In characteristic zero there are no
vanishing reported scalars, so $\lambda_\R=\lambda_\C=0$. Apply
Theorem~\ref{thm:compiler}.
\end{proof}

\begin{remark}
The theorem is a statement on programs satisfying the given
reporting convention. One need not decide this semantic condition
for arbitrary programs. In the applications of
Section~\ref{sec:program} the final update of the digit sequence
uses the most significant digit one, so the condition holds by
construction. One could also force the last update before each
report to be $s\mapsto(s+1)/2$.
\end{remark}

\section{An arithmetic schedule of reports}\label{sec:arith}

We can now choose the timing of the reports. There are two
independent requirements. The scalar distinguishes one characteristic
from the others at a given time. Large gaps between reporting times
will distinguish polynomial expressions in the resulting real
numbers.

\subsection{Lacunarity measured in actual instructions}

\begin{lem}\label{lem:gaps}
Given a uniform enumeration of the pairs $(p,j)$, one can construct
a program with the instructions of Section~\ref{sec:program}
which reports exactly once per distinct pair. A report of $(p,j)$
has scalar $p/2^\ell$ for the bit length $\ell$ of $p$. If the
times of successive reports are $t_1,t_2,\ldots$ and there are
infinitely many, then $t_1>0$ and
\[
 t_{i+1}/t_i\longrightarrow\infty .
\]
\end{lem}
\begin{proof}
First build the counter program suppressing duplicates and preparing
the digits as in Section~\ref{sec:program}. Include an initial idle
step. We call its elementary operations the simulated steps. The
program will be slowed by an extra counter containing a positive
integer budget $b$, initially one. Each simulated step contributes
one unit to $b$, using a bounded number of implementing steps,
including whatever state changes are needed to preserve the original
branch. A report takes just one reporting state. All extra bookkeeping
states are nonreporting and keep the scalar unchanged.

Immediately after report $i$, multiply the current budget by $i+2$,
using an additional unary counter for the multiplier. Move each unit
out of the old budget and add a copy of the multiplier to a fresh
budget. In each such addition empty the multiplier into a temporary
counter while adding to the new budget, then restore the multiplier.
At the end swap the two budget roles in the finite control. Increment
the multiplier for the next report. The cost of the pause, including
bookkeeping, lies between $(i+2)b$ and $C(i+2)b$ for a fixed $C$.
In particular the budget is multiplied, rather than incremented
by the time spent in the pause itself.

Write $b_i$ for the budget entering pause $i$. The simulated steps
so far have cardinality at most $b_i$. The earlier pause costs are
bounded in total by
\[
 C\sum_{j<i}(j+2)b_j\le C\sum_{j<i} b_{j+1}
 \le \tfrac32 C b_i,
\]
because $b_{j+1}\ge(j+2)b_j\ge3 b_j$. Thus $t_i\le C' b_i$ with a
fixed $C'$ including initialization. The next report time is at least
$(i+2)b_i$, proving the claim. If no next report occurs the program
can continue simulating forever without affecting earlier reports.
\end{proof}

An idle period chosen only from the report number, without accounting
for elapsed work, would not give this conclusion. The enumeration may
itself involve very long calculations before an early report. The
budget estimate covers such a delay regardless of its source.

\subsection{A simultaneous approximation lemma}

Let $c\ge3$. Consider a finite or infinite sequence of strictly
increasing positive integers $t_j$ labeled by elements $p_j$ of a
countable set. Suppose that in the infinite case
$t_{j+1}/t_j\to\infty$. Define
\[
 z_p=(1-c^{-1})\sum_{j:\,p_j=p} c^{-t_j}.
\]
For any prefix of $j$ reports write $z_{p,j}$ for the corresponding
partial sum.

\begin{lem}\label{lem:numbers}
The following statements hold.
\begin{enumerate}
\item $z_p=0$ exactly for an unused label. Distinct used labels
give distinct values, ordered by first occurrence with the earlier
label giving the larger value.
\item A finitely occurring label gives a rational value. The values
of all labels occurring infinitely often are Liouville numbers
and form an algebraically independent family.
\end{enumerate}
\end{lem}
\begin{proof}
For the first assertion all terms are positive. If a label first
appears at time $t$, its first contribution is $(1-c^{-1})c^{-t}$.
A label first appearing later contributes at most the full tail
after $t$, namely $c^{-t-1}$. The former is larger for $c>2$.

Finite sums are rational. If $p$ occurs infinitely often, truncate
at one of its report times $t$ and let $t'$ be its next time.
The denominator divides $c^{t+1}$ and the tail is positive and
at most $c^{-t'}$. The quotients $t'/(t+1)$ tend to infinity.
If the limit were a rational with denominator $q$, the positive
difference from the truncation would be at least $1/(q c^{t+1})$.
This is impossible for large $t$. Since the truncations are distinct
and converge to an irrational, their reduced denominators tend to
infinity. The error bound gives the Liouville property and hence
transcendence by the elementary Liouville inequality \cite{Cassels}.
For completeness, near a real algebraic number of degree $d$ the
absolute value of its integral minimal polynomial at a distinct
rational of denominator $b$ is at least $b^{-d}$, and the mean
value theorem bounds it above by a constant times the distance.

For simultaneous independence take finitely many labels occurring
infinitely often. Use their partial sums through the \emph{global}
report $j$ as the coordinates of $\mathbf z_j$, and write
$\mathbf z$ for the limit. Assume a nonzero polynomial
$P\in\Z[X_1,\ldots,X_m]$ vanishes there and choose one of least
total degree $d$. We have $d>0$. On the unit cube a bound on the
first derivatives gives
\[
 |P(\mathbf z_j)|\le C_P c^{-t_{j+1}},\qquad
 c^{d(t_j+1)}P(\mathbf z_j)\in\Z .
\]
The second relation follows because every coordinate denominator
divides the same $c^{t_j+1}$. For all sufficiently large $j$ the
integer displayed has absolute value less than one, so every such
truncation is an exact zero of $P$.

For each coordinate $i$ there are infinitely many late steps from
$\mathbf z_{j-1}$ to $\mathbf z_j$ with a change only in coordinate
$i$, and with that change nonzero. The difference quotients of $P$
along these steps vanish and tend to $\partial_i P(\mathbf z)$.
This follows by the one-variable mean value theorem along each
segment, since both endpoints tend to $\mathbf z$. Thus all partial
derivatives vanish there. A nonconstant polynomial over the
rationals has at least one nonzero partial derivative, of smaller
total degree. This contradicts minimality.
\end{proof}

The argument uses the common time scale for the simultaneous
denominator bound. Taking independently sparse sequences for
different primes would give Liouville values individually but would
not justify the same conclusion on polynomial relations.

\section{Fixing the zero-error parameters}\label{sec:capacity}

We next ensure that our infinite family of arithmetic distinctions
takes place with all independence numbers of powers known. We use
one elementary construction, valid for any starting graph $G_0$.

For two graphs, the strong product joins two distinct pairs when
in each coordinate the entries are equal or adjacent. Write
$G^{\boxtimes j}$ for the product of $j$ copies and
\[
 \Theta(G)=\sup_{j\ge1}\alpha(G^{\boxtimes j})^{1/j}.
\]
We use the orthonormal representation formulation of
$\vartheta(G)$ \cite{Lovasz}. Assign a real unit vector $v_i$ to
each vertex, orthogonal at distinct nonneighbors. A unit handle
$h$ gives cost at most $A$ when
$|\langle h,v_i\rangle|^2\ge1/A$ for every $i$. The infimum cost is
$\vartheta(G)$. A certificate of cost $A$ bounds
$\alpha(G^{\boxtimes j})$ by $A^j$ for every $j$: take tensor
products of the vectors and of the handle. Distinct elements of
an independent set are orthogonal in at least one coordinate,
and the sum of squared handle overlaps is at most one by Bessel's
inequality. This also gives the usual lower bound
$\alpha(G)\le\vartheta(G)$.

Let $E_T$ denote an edgeless graph on $T$ vertices.

\begin{prop}\label{prop:capacity}
Fix an integer $U\ge |V(G_0)|$ and $T=24U$. Define
\[
 G=(G_0\sqcup 10U\,C_5)\vee E_T ,
\]
where the coefficient denotes disjoint copies. Then $G$ is connected
of diameter two,
\[
 \alpha(G^{\boxtimes j})=T^j\ (j\ge1),\qquad
 \Theta(G)=\vartheta(G)=T,
\]
and in each rank model $R(G)=R(G_0)+25U$.
\end{prop}
\begin{proof}
For $G_0$ use private unit coordinates with handle their normalized
sum, at cost at most $U$. For the pentagon take five unit vectors
with first coordinate $5^{-1/4}$ and remaining two coordinates on
a circle equally spaced in cyclic order. The two vectors for
nonneighbors have inner product
\[
 \frac{1}{\sqrt 5}
  +\left(1-\frac1{\sqrt 5}\right)\cos(4\pi/5)=0 .
\]
The first coordinate axis as handle has cost $\sqrt5$.

For a disjoint union, use orthogonal summands for the representations.
If their costs are at most $a_i$, take handle components weighted by
$\sqrt{a_i/\sum_j a_j}$. This gives cost at most the sum. Thus the
first side of the join has cost at most
\[
 U+10U\sqrt5 <24U .
\]
An edgeless graph of order $T$ has cost $T$ by private coordinates.
For a join one may identify the two handles along a single unit
direction and put their perpendicular spaces in separate summands.
This works because there are no orthogonality requirements across
the join. The resulting cost is at most $T$. The independent set
of size $T$ and its Cartesian powers prove all claimed equalities
by the handle bound.

In both rank models $R(E_T)=T$ because a clique of mutually
annihilating rank-$r$ idempotents has total rank $Tr$ and such a
clique can be realized on coordinate summands. By
Lemmas~\ref{lem:operations} and \ref{lem:penta},
\[
 R(G)=\max\{R(G_0)+10U\cdot 5/2,\ 24U\}=R(G_0)+25U .
\]
The join connects the sides completely. Every absent edge has a
common neighbor on the opposite side, and the second side has at
least two nonadjacent vertices.
\end{proof}

The equality of these power profiles is exact. None of the preceding
series will be a formula for a transcendental Shannon capacity.
In fact the mechanism deliberately separates the rank values from
the independent-set witnesses defining capacity.

\section{Proof of the main theorems}\label{sec:main}

\subsection{Uniform construction}

\begin{proof}[Proof of Theorem~\ref{main:program}]
Apply Lemma~\ref{lem:gaps} to the uniform enumeration. Use the
resulting finite program in Theorem~\ref{thm:discount} with a single
integer $c$ above its threshold. In odd characteristic $p$, the
reported register $p_j/2^{\ell_j}$ vanishes exactly when $p_j=p$.
Thus we obtain
\[
 \HH(G_0;\FF_p)=N_0-z_p.
\]
By Proposition~\ref{prop:invariance} this holds in every field of
the same characteristic. In characteristic zero the bound and the
projective rank of the complement equal $N_0$. Characteristic two
has the strict lower bound $N_0+1$.

Take $U=|V(G_0)|$ and apply Proposition~\ref{prop:capacity}, replacing
$N_0$ by $N=N_0+25U$. This is a common shift for all the rank
models. Lemma~\ref{lem:numbers} applies since we enumerated exactly
one report for each distinct pair. Integer translation and sign
change preserve rationality and the Liouville property. They preserve
algebraic independence as well: the substitution $X_i\mapsto N-X_i$
is an automorphism of the polynomial ring over $\Q$.

For the computability statement run the program for times
$0,\ldots,h$. Compute the finite rational truncation of $z_p$ and
subtract it from $N$. The largest possible missing contribution is
\[
 (1-c^{-1})\sum_{t>h}c^{-t}=c^{-h-1}.
\]
This gives the required uniform approximations, including when
the program never reports again. To bound $z_p$ uniformly for large
primes, choose $h$ with this last expression small and exclude the
finitely many primes reported up to time $h$. The construction even
gives a computable modulus of convergence along the primes by taking
the maximum of those finitely many primes, or zero if none occur.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:sep}]
Take every $W_p=\N$ by an enumeration of all pairs. All odd-prime
values are distinct and less than $N$, while the value in characteristic
two is strictly greater than $N$. Proposition~\ref{prop:invariance}
gives equality within each characteristic. All odd-prime values are
Liouville and algebraically independent by
Theorem~\ref{main:program}. That theorem gives the remaining graph
properties.
\end{proof}

\subsection{The complexity of exact arithmetic}

A set $A\subseteq\N$ is $\Sigma^0_2$ if it is definable by
$\exists i\,\forall j\,R(e,i,j)$ with computable predicate $R$.
Complements give the class $\Pi^0_2$. We use the standard numbering
of c.e.\ sets by programs \cite{Rogers,Soare}. To specify a set
of odd primes, use their computable increasing enumeration
$p_0,p_1,\ldots$. These complexity assertions concern subsets of
the integers; the fields themselves are not given by arbitrary
presentations.

\begin{lem}\label{lem:fin}
In a standard effective enumeration $(V_e)$ of the c.e.\ sets the
index set $\{e:V_e\text{ finite}\}$ is $\Sigma^0_2$-complete.
\end{lem}
\begin{proof}
Finiteness means that for some bound all enumeration stages
produce only numbers less than that bound. For hardness take
$\exists i\,\forall j\,R(e,i,j)$ as above. At stage $s$ output
the least $i\le s$ passing all tests through $s$, or $s+1$ if none
passes. If a witness exists the outputs stabilize at the least
witness, because all smaller indices eventually fail a test. If
none exists the outputs tend to infinity, since each bounded set of
candidates is eventually eliminated. The resulting enumeration
program has an index computable from $e$ by inserting that number
as a parameter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:complex}]
For $p_e$ enumerate
\[
 W_{p_e}=\{0\}\cup\{1+j:j\in V_e\}.
\]
Dovetail over $e$. All primes have nonempty sets, and finiteness is
preserved. Apply Theorem~\ref{main:program}. Lemma~\ref{lem:fin}
gives the lower bounds. Equality of the rationality and algebraicity
sets follows from the Liouville conclusion. For the second example,
take the requested computable enumeration and report one new pair
for each prime, in that order. Equivalently in the proof of
Lemma~\ref{lem:gaps} use a serial generator of the given list
without dovetailing across different primes. Report preparation and
the pauses do not reorder it. By Lemma~\ref{lem:numbers} a prime
appearing earlier has larger $z_p$ and thus smaller $N-z_p$.
\end{proof}

There is also an intrinsic upper bound when the numerical evaluation
algorithm is supplied. If a family of reals $r_e$ is uniformly
computable, write $r_{e,s}$ for rational approximations of error at
most $2^{-s}$. Then
\[
 r_e\in\Q\quad\Longleftrightarrow\quad
 \exists q\in\Q\ \forall s\quad |r_{e,s}-q|\le 2^{-s}.
\]
Likewise the condition that a given integer polynomial vanishes
at $r_e$ can be tested by a universal number quantifier, by
computing approximations to its value at the same accuracy. The
latter approximations can be obtained using an elementary derivative
bound on a known bounded interval containing $r_e$. Existential
quantification over nonzero integer polynomials gives a $\Sigma^0_2$
algebraicity test. Thus the complexity in
Theorem~\ref{main:complex} is maximal for these predicates even
among arbitrary uniformly computable reals. This upper bound has
not assumed that fractional Haemers bounds of arbitrary graphs
are uniformly computable.

\subsection{The role of finite dimension}

The infinitely reporting primes give nonattainment of the fractional
infimum, since every finite ratio is rational. More is true about
how the required block sizes depend on the prime. We record two
consequences concerning the difference between approximation and
deciding exact strict improvement.

\begin{cor}\label{cor:escape}
For the graph of Theorem~\ref{main:sep}, fix $d_0$. For all
sufficiently large primes $p$, every fitting matrix of block size at
most $d_0$, over any field of characteristic $p$, has ratio at least
$N$. Yet $h_G(p)<N$ for each such prime.
\end{cor}
\begin{proof}
For each $d\le d_0$ apply Lemma~\ref{lem:exception} to the ranks
over the algebraic closures. The resulting ranks are at least $dN$
outside finitely many primes. This bounds the rank over any field
in the same characteristic, by the maximal ideal argument at fixed
size in Proposition~\ref{prop:invariance}. The strict inequality is
part of the construction.
\end{proof}

\begin{cor}\label{cor:noncomputable}
There is a fixed graph $G$ and integer $N$ with uniformly computable
odd-prime bounds, such that no total computable function of $p$
bounds the least witnessing block size whenever $h_G(p)<N$.
Here a witness is a fitting matrix over $\FF_p$ with rank divided
by block size strictly less than $N$.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:semidecide} in its constructive direction
to a c.e.\ nonrecursive set of odd primes, for example the increasing
prime encoding of the halting set \cite{Turing}. If there were
such a bound, the finitely many fitting tests up to that bound
over a finite field would decide the set. The same reasoning works
for an eventual bound with finitely many exceptional primes, since
the answers at those primes could be hardwired.
\end{proof}

In the second corollary the absence of a total bound is conditional
on finding a strict improvement, and the set of primes with an
improvement is undecidable. On a graph for which every prime has
one, a serial search is already total. Conflating these cases would
give an incorrect block-size conclusion for the graph of
Theorem~\ref{main:sep}.

\section{Simultaneous programming of a sequence of graphs}\label{sec:joint}

In Theorem~\ref{main:program} a single integer label is tested by
the characteristic of a field. A second index can be encoded by
the graph. We give the extension since simultaneous independence
of the resulting two-dimensional array cannot be inferred by
applying that theorem separately to each row.

\begin{thm}\label{thm:array}
Suppose $W_{i,p}$ is uniformly c.e.\ in $i\in\N$ and odd primes $p$.
There is an effective sequence of finite graphs $G_i$ and positive
integers $N_i$ such that the values
\[
 z_{i,p}=N_i-\HH(G_i;\FF_p)
\]
are in $[0,1]$, vanish exactly on empty entries, are rational exactly
on finite entries and are pairwise distinct on all nonempty entries.
The values at infinite entries are \emph{jointly} algebraically
independent Liouville numbers. The same joint independence holds for
the graph bounds themselves at those entries. The graphs can all
have the power guarantees of Theorem~\ref{main:sep} with integers
$T_i$ computed from $i$. For any prescribed finite number of rows
the common shifts $N_i$ and the integers $T_i$ can each be made
constant throughout those rows.
\end{thm}

\subsection{A uniform clock}

Enumerate distinct triples $(j,p,n)$ with $n\in W_{j,p}$. Use the
digit and pause schedule of Lemma~\ref{lem:gaps}. The program has an
extra target counter, initially $i$, which the underlying enumerator
does not use. It is to report the prime only on events with $j=i$.
For the proof we require that the duration of every test be
independent of $i$, and that every event, whether or not reported,
initiate a pause at the same global time.

The enumeration can prepare a unary copy of $j$ twice by ordinary
counter instructions, without access to the target counter. For
one event do the following.
\begin{enumerate}
\item Carry out exactly $j$ comparison rounds controlled by the first
copy of $j$. Each round decrements the target if possible and counts
a success on a new scratch counter. On failure set a finite control
flag. Use idle transitions so all branches have the same duration.
\item Check whether the target has reached zero. Restore the unit
consumed by a test on a positive target. The event is selected
exactly if the target reached zero and no decrement failed. Remember
this bit in the finite control.
\item In exactly $j$ rounds controlled by the second copy, undo one
successful decrement per round as long as the scratch counter is
positive. After it empties, use idle steps. Again all branches have
fixed duration. The target is restored to $i$ and the scratch counter
to zero.
\item Spend one step in the appropriate reporting or nonreporting
state. Then merge the paths and carry out the pause for that global
event.
\end{enumerate}
All finite choices can be padded because the differing paths within
each round have bounded length. The two counters controlling the
numbers of rounds are independent of the target. Equality is also
tested correctly for $j=0$, when the two loops consist only of the
exit checks. The budget counts every simulated instruction including
the comparison steps. Hence the sequence of potential reporting
times is identical for all target indices, and consecutive global
times have ratios tending to infinity if there are infinitely many.

\subsection{Charging the nonzero initialization}

The physical clock starts at zero in every row. We modify the
presentation to give the target counter its initial value without
introducing $i$ initial time steps. In $\mathbf X^0$ put
$L^i,L^{-i}$ for the target pair. This changes only the root
equations. The transition polynomial and all readout expressions
are unchanged. For the intended configurations the counters now
have values at most $i+t$, so the error estimate in
Lemma~\ref{lem:iterate} uses
\[
 \sum_{t\ge0}(i+t+1)^3/B_0^{t+1}
 \le 26(i+1)^3 .
\]
The common base $B_0$ still bounds the one-step expression sizes.
When replacing the initial coordinates by block diagonal matrices
in Lemma~\ref{lem:transport}, the two new words commute with $P$
up to rank $i\eta$ by telescoping. This may increase the effective
constant in the readout bound, but leaves $B_0$ unchanged. The
finite models already permit the two required powers. Thus the
same integer $c$ works in all rows. The finite penalty, and hence
the graph itself, may depend on $i$.

\begin{proof}[Proof of Theorem~\ref{thm:array}]
Use the common schedule and the last initialization. For each
$(i,p)$ the discounted series in the proof of
Theorem~\ref{thm:discount} has exactly the global times carrying
label $(i,p)$. Apply Lemma~\ref{lem:numbers} to the countable set
of these labels. Since subtracting each coordinate from its own
integer constant preserves algebraic independence, this proves the
joint assertion. For an infinite sequence apply
Proposition~\ref{prop:capacity} separately to each graph.

For a finite batch first take the graphs before that last operation.
Let $N'$ be the maximum of their current integer constants. In row
$i$ add $N'-N_i$ isolated vertices by disjoint union, where $N_i$
here denotes the current constant. This raises the bounds by the
same amount by Lemma~\ref{lem:operations}. Take $U$ to be the maximum
of the new graph orders and apply Proposition~\ref{prop:capacity}
with this common $U$. All final constants are $N'+25U$ and the
capacity is $24U$ throughout. The array of differences is unchanged.
\end{proof}

\begin{cor}\label{cor:polynomials}
There is an effective sequence of connected graphs such that for
every nonzero rational polynomial in any finite list of distinct
graph and odd-characteristic pairs, substitution of the corresponding
fractional Haemers bounds gives a nonzero real. For any fixed
finite number of graphs the assertion holds with identical
independence numbers in every strong power across those graphs.
\end{cor}
\begin{proof}
Use $W_{i,p}=\N$ for every pair.
\end{proof}

This is an assertion about all finite polynomial tests
simultaneously. In particular, numerical nearness of two columns to
the same characteristic-zero limit imposes no rational polynomial
relation between them. The common base is used here to guarantee
integrality after multiplication of a polynomial evaluation on the
truncations by one power of $c$.

\section{Further consequences and limits of the construction}\label{sec:limits}

\subsection{A finite-prefix comparison principle}

Suppose the reporting program of Theorem~\ref{thm:discount} uses
only primes as its numerators, so at any time at most one odd
characteristic has a nonzero loss. For distinct odd primes $p,q$
let $t$ be the first report of either prime, and suppose it is a
report of $p$. For $G$ obtained by the common capacity construction,
\[
 (1-2/c)c^{-t}
 \le h_G(q)-h_G(p)\le c^{-t}.
\]
The lower bound follows by subtracting the full possible later tail
from the first digit and the upper bound by including that full
tail. The difference is zero if neither prime is ever reported.
In particular, when both values are distinct, their difference
determines a time scale within fixed factors. This observation does
not require sparse reports or algebraic independence.

\begin{prop}\label{prop:strict}
For a fixed finite graph one can make the strict comparison relation
on ordered pairs of odd primes c.e.-complete even though all the
values at those primes are rational and uniformly computable.
\end{prop}
\begin{proof}
Take a nonrecursive c.e.-complete set $A\subseteq\N$, for instance
the halting set. Reserve the prime three and computably biject the
other odd primes with the indices $e$. At the prime $p_e$ for
index $e$ use $\{0\}$ if $e\in A$ and the empty set otherwise.
Never report three. All the corresponding odd-prime values in
Theorem~\ref{main:program} are rational. Now
$h_G(p_e)<h_G(3)$ exactly for $e\in A$. Strict comparison of two
uniformly computable real families is c.e.\ by looking for disjoint
certified rational intervals in the required order. This supplies
both the reduction and the upper bound.
\end{proof}

It follows that no algorithm on the odd primes can be guaranteed to
return the exact numerator and denominator of the rational answer for
that graph. Such a procedure would decide the displayed comparison.
By contrast, every prescribed numerical precision admits a uniform
algorithm. The example separates exact evaluation from approximation
without using irrational values for either input to a comparison.

\subsection{Two finite graph families from one construction}

The intermediate packing graphs are also of independent interest.
For the unweighted graph $H$ of Section~\ref{sec:opt}, the algebraic
packing number over each field of odd characteristic has the form
\[
 s(H)=Kb+\lambda_k .
\]
The graph from the layer formula has the opposite sign for the
variation in $\lambda_k$. Thus, at characteristics with infinitely
many reports, the packing optimum is irrational and unattained in
finite dimension. If every odd prime occurs infinitely often, the
packing numbers are jointly algebraically independent across all
those primes as well. In characteristic two the estimate is an upper
bound $Kb-1$, and in characteristic zero the value is $Kb$. This
provides a separation on the side of variable individual ranks before
the equal-rank requirement is imposed.

\subsection{Graph polynomials and equal capacity}

For a finite tuple of graphs and $P\in\N[X_1,\ldots,X_s]$, evaluate
$P$ using disjoint union as addition and strong product as
multiplication. Use a single isolated vertex as the unit, and take a
positive integer coefficient to mean that many disjoint copies.
We consider nonzero polynomials, so the resulting graphs are
nonempty. Graph identities in this paragraph can be understood up to
isomorphism, since strong product distributes over disjoint union.

We recall the multiplicativity of the fractional Haemers bound
\cite{BC}. For fixed $k$ write $h(G)=\HH(G;k)$. Then
\[
 h(G\boxtimes H)=h(G)h(H).
\]
Indeed tensoring fitting matrices and permuting block indices gives
the upper bound, since any nonadjacent pair of distinct vertices of
the product has a pair of distinct nonneighbors in some coordinate.
For the lower bound let $M$ fit the product with block size $d$.
Group rows and columns by the first graph. Each diagonal group
$M_{g,g}$ fits $H$ and has rank at least $d\,h(H)$. With $r$ the
minimum of those ranks, independently in each diagonal group select
$r$ rows and $r$ columns giving an invertible minor. Apply the row
and column selections to the entire matrix. Multiply each retained
group of rows on the left by the corresponding inverse so the
diagonal groups become $I_r$. All off-diagonal groups for nonedges
of $G$ remain zero. Hence
\[
 \rk M\ \ge\ r\,h(G)\ \ge\ d\,h(H)h(G).
\]
This proof uses neither a common optimizing block size for $G,H$
nor attainment of either infimum.

\begin{cor}\label{cor:free}
There is an effective sequence of graphs $G_i$ with the following
simultaneous properties. Distinct nonzero polynomials with
nonnegative integer coefficients in these graphs give distinct
fractional Haemers bounds at \emph{every} odd characteristic.
For every nonzero polynomial $P$ in finitely many of them, the
resulting graph $D$ satisfies
\[
 \alpha(D)=\Theta(D)=\vartheta(D)=P(T_1,\ldots,T_s)
\]
where the $T_i$ are their respective supplied integers. In
particular, on any prescribed finite number of generators one
can have a common value of all three parameters and still obtain
injectivity of polynomial evaluation at every odd characteristic.
\end{cor}
\begin{proof}
Take the sequence of Corollary~\ref{cor:polynomials}, indexing
the finitely many generators used in a given polynomial by
$1,\ldots,s$. Disjoint union adds the bound by
Lemma~\ref{lem:operations}, and we have just proved the product
rule. Substitution of the individual values therefore gives the
exact value on the polynomial graph. If two distinct polynomials
gave equality, their difference would contradict algebraic
independence in that characteristic.

Disjoint unions add attainable independent-set sizes, and strong
products multiply them by taking Cartesian products. Matching
handle upper bounds are obtained by the weighted orthogonal sum
of Section~\ref{sec:capacity} and by tensoring handles, respectively.
Starting with the certificates of Proposition~\ref{prop:capacity}
gives the asserted equalities. Common $T_i$ in any prescribed
finite batch are available by Theorem~\ref{thm:array}.
\end{proof}

For example, in a batch of two graphs with common $T$ consider
$X_1^2+X_2^2$ and $2X_1X_2$. Both evaluated graphs have independence
number, capacity and Lov\'asz number $2T^2$, and the same conclusion
for powers after raising the value to the power. At each odd prime
the difference of the fractional bounds equals the positive square
of the difference of the two generator values. More generally, all
monomials of the same total degree in a common batch have identical
independence-number profiles in the powers. A single odd-prime
evaluation distinguishes every pair of distinct such monomials.

\subsection{Limits}

The construction does not prescribe the exact fractional Haemers
bound in characteristic two. The event equations in that field
force a loss, and the penalty makes the loss exceed a fixed positive
amount in the graph value. The block denominators and the two-event
sign calculus used elsewhere require two to be invertible. An
analogous programming theorem simultaneously prescribing the
exceptional column would need an additional argument.

We obtain upper semicontinuity at characteristic zero for every
graph by Lemma~\ref{lem:exception}, and continuity there in our
examples. It is natural to ask which rates of convergence, or
failures of convergence, can occur for general graphs. Another
question concerns the minimum order of a graph distinguishing a
given finite set of primes. The existence proof gives very large
graphs. It expands words into lists, uses many assignment sectors
and then adds layers. Neither a small example separating all
characteristics nor good finite-size estimates follow from these
operations.

\end{document}